\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{fullpage,mathpazo,courier,microtype}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{enumitem,needspace,booktabs}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,allcolors=MidnightBlue]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\renewcommand{\ge}{\geqslant}

\renewcommand{\le}{\leqslant}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\eps}{\varepsilon}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\theoremstyle{plain}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newtheorem{open}{Open Question}
\crefname{open}{open question}{open questions}
\Crefname{open}{Open Question}{Open Questions}
\newcommand{\Prob}{\mathbb P}
\allowdisplaybreaks[2]
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\B}{\mathbb B}
\newcommand{\lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\diam}{\operatorname{diam}}

\title{\textbf{Nearly Tight Prefix Discrepancy in the Cube, and More}}
\author{Nisarg Shah\\University of Toronto}
\makeatletter
\let\@date\@empty
\makeatother
\hypersetup{pdftitle={Nearly Tight Prefix Discrepancy in the Cube, and More},pdfauthor={Nisarg Shah},bookmarksopen=true,bookmarksopenlevel=1}

\begin{document}
\maketitle

\begin{abstract}
In the signed series problem, we choose a sign for each vector in an ordered sequence so that every prefix sum stays small. We prove that every sequence of vectors in $[-1,1]^m$ has a signing for which all prefix sums have infinity norm $O(\sqrt m\log(2m))$, regardless of the length of the sequence. This is within a logarithmic factor of the lower bound of $\Omega(\sqrt m)$. The best previous bound independent of the length was $O(m)$.

For sparse vectors, we show that for every $d\ge2$ there are binary vectors with exactly $d$ ones for which every signing has a prefix of infinity norm at least $2^{d-4}$. This answers a question of \citet{BJMSS22}, who asked whether the $O(d)$ bound of the Beck--Fiala theorem extends to all prefixes. Even if their $\ell_1$ norms are at most one, real vectors with at most $d$ nonzero entries can force infinity norm arbitrarily close to $2^{d-1}$.

When a randomized algorithm must choose the signs online against an oblivious adversary, we determine the optimal bound for $n\ge m\ge2$ vectors in every $\ell_p$ ball up to constant factors. In the cube at constant failure probability, it is $\Theta(\sqrt{m+\log(2m)\log(2n)})$. For online Beck--Fiala at constant failure probability, we show that a bound of $O(\sqrt d)$ for $n\ge d\to\infty$ requires $d=\Omega(\log n\log\log n)$, even for binary vectors, and that this suffices when $m$ is polynomial in $d$. We extend our bounds to any number of colors, to rooted trees, and to arbitrary norms. Finally, for every $k\ge3$ and every fixed finite $p\ge1$, we determine up to constant factors how small the $p$-mean of the prefix discrepancies of $k$ permutations can be made in the worst case.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}

Consider a list of vectors $v_1,\ldots,v_n$ in the $m$-dimensional cube $[-1,1]^m$. We can add or subtract each vector, but we have to process them in the given order. How small can we keep every coordinate of the running sum? Equivalently, we seek signs $\eps_1,\ldots,\eps_n\in\{-1,1\}$ minimizing
\[
 \max_{1\le t\le n}\left\|\sum_{i=1}^t\eps_i v_i\right\|_\infty .
\]
This is the \emph{signed series problem} in the cube, and the minimum is the \emph{prefix discrepancy} of the sequence. The order matters even when we know the entire list in advance. For example, if we care only about the final sum, we can leave at most $m$ vectors undecided by moving fractional signs in the null space. A prefix can contain some, but not all, of the vectors whose changes cancel in this procedure.

\subsection{Our Results}\label{sec:results}

We begin with the cube and with sparse vectors, where all vectors are known in advance. We then turn to online signing and to several extensions. \Cref{tab:results} compares our main bounds with the best previous ones.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Setting}&\textbf{Previous bounds}&\textbf{This paper}\\
\midrule
Cube, any length&$O(m)$~\citep{BG81}&$O(\sqrt m\log(2m))$ (\Cref{cube})\\
Binary, $d$ ones&$\Omega(d)$~\citep{Kin26}&$2^{d-4}$ (\Cref{main})\\
Sparsity $d$, $\|v_i\|_1\le1$&$\Omega(d)$~\citep{CS}&$(1-\eta)2^{d-1}$ (\Cref{l1})\\
Online cube, $n\ge m\ge2$&$O(\sqrt m)$ for $n\le e^{cm/\log^2(em)}$~\citep{Hmadi}&$\Theta(\sqrt{m+\log(2m)\log(2n)})$ (\Cref{cubeonline})\\
Sparsity for online $O(\sqrt d)$&$d=\Omega(\log n)$~\citep{KRR}&$d=\Omega(\log n\log\log n)$ (\Cref{sparse})\\
$p$-mean, $3\le k\le n$ orders&$\Omega(\sqrt{\log n})$ for $k=6$, $p=2$~\citep{F}&$\Theta_p(\sqrt{k\log(2n/k)})$ (\Cref{pmean})\\
\bottomrule
\end{tabular}
\caption{A summary of our main results. All bounds in the second, third and fifth rows are lower bounds. The online bounds are at constant failure probability, the fifth row is for $n\ge d\to\infty$, and $c>0$ is an absolute constant.}\label{tab:results}
\end{table}

\paragraph{The cube.} \citet{BG81} proved a bound of $O(m)$ for every length, and in fact for the unit ball of every norm. In the cube, a Hadamard matrix forces $\Omega(\sqrt m)$ for $n\ge m$. \citet{Spe86} proved a matching bound of $O(\sqrt m)$ for $n=O(m)$. Whether $O(\sqrt m)$ suffices for every length is a well-known open problem~\citep{Spe86,BJMSS22,BN}. We prove a bound of $O(\sqrt m\log(2m))$ for every length (\Cref{cube}), leaving only a logarithmic gap. A separate online argument gives the sharp $\Theta(\sqrt m)$ whenever $n\ge m$ and $\log(2n)=O(m/\log(2m))$ (\Cref{cubeonline}).

When the vectors and the prefix sums are measured in $\ell_p$, the proof for the cube gives $O_p(\sqrt{m\log(2m)})$ for each fixed $2<p<\infty$ (\Cref{offline}). The previous bound was $O(m^{1-1/p})$, due to \citet{Eucl}, who also determined the sharp order $m^{1/p}$ for $1\le p\le2$.

\paragraph{Prefix Beck--Fiala.} Suppose that each vector has at most $d$ nonzero entries, each in $[-1,1]$. The Beck--Fiala theorem~\citep{BF81} gives a bound of $O(d)$ for the final sum. \citet{BJMSS22} ask whether $O(d)$ also holds for all prefixes. \citet{Kin26} proved a linear lower bound for binary vectors, which ruled out $O(\sqrt d)$, the prefix analogue of the Beck--Fiala conjecture. \citet{CS} proved a linear lower bound for vectors of $\ell_1$ norm at most one. This disproved the $\ell_1$ prefix Beck--Fiala conjecture of \citet{BRS24}, which predicts a constant bound for such vectors. Both lower bounds are consistent with a bound of $O(d)$ for entries in $[-1,1]$.

We answer the question of \citet{BJMSS22} in the negative. There are binary vectors with exactly $d$ ones for which every signing has a prefix of infinity norm at least $2^{d-4}$ (\Cref{main}). For real vectors of sparsity at most $d$ we obtain nearly $2^{d-1}$, even under the constraint that their $\ell_1$ norms are at most one (\Cref{l1}). The dimension and the length grow with the construction. Whether there is a bound depending only on $d$ remains open. For $d=2$, a constant bound was proved by \citet{LR} and \citet{Wang}.

\paragraph{Online signing.} Suppose now that the vectors arrive one at a time, and a randomized algorithm must choose each sign before seeing the next vector. The input is fixed in advance. For $n=m$, \citet{AT} obtained $O(\sqrt m)$ in the cube, resolving a conjecture of \citet{KRR}. In fact, they allow $n$ to be nearly exponential in $m$, and the result of \citet{Hmadi} allows $\log(2n)\le cm/\log^2(em)$ for an absolute constant $c>0$. We show that at constant failure probability, a bound of $O(\sqrt m)$ is possible for $n\ge m\ge2$ exactly when $\log(2n)=O(m/\log(2m))$. More generally, for every $n\ge m\ge2$ and $0<\delta\le1/4$, we determine the optimal bound at failure probability $\delta$ up to an absolute constant factor. In the cube, it is $\Theta(\sqrt{m+\log(2m)\min\{n,\log(2n/\delta)\}})$ (\Cref{cubeonline}). We also give the corresponding bound for the unit ball of $\ell_p^m$ for every $1\le p\le\infty$ (\Cref{online}).

\paragraph{Online Beck--Fiala.} How sparse can the input be while still admitting an online bound of $O(\sqrt d)$? \citet{AT} and \citet{Hmadi} brought the sufficient sparsity down to nearly logarithmic in $n$. The latter obtains the bound for $d=\Omega(\log n(\log\log n)^2)$ in arbitrary dimension. A lower bound of \citet{KRR} for two-dimensional vectors rules out $2\le d=o(\log n)$. At constant failure probability and for $n\ge d\to\infty$, we show that $d=\Omega(\log n\log\log n)$ is necessary, even for binary inputs. It suffices whenever $\log\log(e^2m)=O(\sqrt{\log(2d)})$, and in particular when $m$ is polynomial in $d$ (\Cref{sparse}). Our upper bounds allow all vectors with $\|v_i\|_\infty\le1$ and $\|v_i\|_2\le\sqrt d$. For arbitrary $m$, we give a bound of $O(\sqrt{d+\log(2n/\delta)\log^2(2d)})$ at failure probability $\delta$ (\Cref{upper}).

\paragraph{Many colors.} In a partition into $k$ colors, we can ask that each color receive a specified share of every prefix sum. \citet{BD} gave a bound of $O(m)$ for equal shares in general norms, independently of the length and of $k$. We obtain our signing bounds up to absolute constant factors for any number of colors and any fixed shares (\Cref{multicolor}). Online, the shares may vary with the arrival, and the vector itself may depend on the chosen color (\Cref{allocation}).

\paragraph{Rooted trees.} We can also replace the list by a rooted tree and ask for one signing that balances all paths from the root. For $N$ vertices and vectors in the cube, scaling the inputs by $1/\sqrt m$ in the bounds of \citet{BJMSS22} and \citet{KRR} gives $O(\sqrt{m\log(2mN)})$. We give a bound that depends on the number $L$ of leaves but not on the depth (\Cref{treeintro}). In the cube, it is $O(\sqrt{m\log^2(2m)+\log(2m)\log L})$, which is sharp when $m\ge2$ and $\log L\ge m\log(2m)$.

\paragraph{Arbitrary norms.} For any norm and any set of allowed steps, we bound all root-path sums, up to an absolute constant factor, by the supremum of the expected norm of a short random walk whose steps may depend on the preceding signs (\Cref{general}). The length of this walk depends only on the dimension and the number of leaves.

\paragraph{Several permutations.} In the last problem, each element has one sign that must work in each of $k$ given orders. \citet{NN} proved that three permutations can require maximum discrepancy $\Omega(\log n)$, and \citet{F} proved a root-mean-square lower bound of $\Omega(\sqrt{\log n})$ for six permutations. For all $k\ge3$, we determine the worst-case optimum of every fixed finite power mean of the prefix discrepancies up to a constant factor. It is $\Theta_p(\sqrt{u\log(2n/u)})$ for $u=\min\{k,n\}$ (\Cref{pmean}). In our lower bound, every coloring has discrepancy at least a constant times $\sqrt{u\log(2n/u)}$ on a constant fraction of the prefixes, and on a constant fraction of the intervals (\Cref{thm}). This rules out a bound of $O(\sqrt k+\log n)$ on the maximum discrepancy, which \citet{BN} noted was consistent with what was known.

\subsection{Our Techniques}\label{sec:techniques}

\paragraph{Comparing an entire sequence.} The difficulty with a very long sequence is easy to see in a probabilistic proof. Even if a rule for taking one step fails with probability exponentially small in $m$, a union bound over the steps eventually becomes useless. We give a comparison for the \emph{entire sequence} whose error is independent of its length. The comparison is stated for a game. Before an opponent picks a sign, we may shift both choices by the same amount. A strategy keeping the states in a small region against all plays of the opponent yields ordinary signs by taking suitable averages. We build on the shifted-sign argument in the proof of the Euclidean signed series theorem by \citet{Eucl}, and on the use of compactly supported distributions for online discrepancy~\citep{AT,Hmadi}.

Here is how we control the error in the comparison. We divide the list into blocks, ending a block as soon as small changes in its coefficients allow a correction in every direction. Until its last step, there is a direction in which every prefix moves only slightly, as long as its movement in the orthogonal directions stays bounded. We project away that direction and apply induction on the dimension, keeping a linear term to account for its effect on the cost. Once the block ends, we can move its starting point slightly while keeping its endpoint fixed. We use this freedom to decrease the Lipschitz constant of the cost of the remaining suffix. This decrease is what makes the errors summable even when the number of blocks is unbounded. \Cref{sec:cube} gives the comparison, the choice of distribution and the extraction of signs. The induction occupies \Crefrange{app:start}{repeat}. For trees, each unbranched part of the tree costs us just one application of the comparison.

\paragraph{Doubling the discrepancy with one more nonzero entry.} Our lower bounds for sparse vectors build on the nested sequences of \citet{Kin26} and the asymmetric pair of coordinates of \citet{CS}. The construction of \citet{CS} nearly doubles the discrepancy when it doubles the sparsity. We achieve the same increase in discrepancy while adding just \emph{one} nonzero entry to each column. To do so, we truncate the other entries, which creates errors. We arrange that any signing witnessing low discrepancy would itself bound the cumulative error of each truncation.

\paragraph{A product density with a convex correction.} For online signing, we use the coupling of \citet{AA} with a distribution whose negative log density has two terms. For $p\ge2$, a sum of one-dimensional potentials keeps the contribution of the dimension to the typical radius at $O(\sqrt m)$, without a factor of $\sqrt q$. A convex function derived from a short random walk allows us to cut off the distribution and to control the extra radius needed for a given failure probability. For the lower bound, we force a large sum by choosing vectors adaptively, and then encode many independent trials of this strategy in a fixed input using the hidden signs of \citet{KRR}.

\paragraph{Splitting colors.} We use the recursive splitting of \citet{BD}. We show how to keep the online failure probability independent of the number of colors. When the vectors depend on the color, balancing each pair of colors touches only two blocks of coordinates, which again avoids a dependence on $k$.

\paragraph{Orders from a tree.} The upper bound for permutations follows from the partial colorings of \citet{SST} by randomly flipping the signs in each successive partial coloring. Our lower bound uses a binary tree whose branches determine the orders. Computing a second moment on selected paths would not suffice, since the selected prefixes may be a vanishing fraction of all tests and the second moment may be concentrated on very few of them. We use a block of elements at each leaf to address the first issue. For the second, we correlate the path sum with a simple random walk.

\subsection{Related Work}\label{sec:related}

\paragraph{Signed series and Steinitz problems.} In the closely related Steinitz problem, one rearranges a sequence of vectors with sum zero so that all prefix sums stay small. By a transference theorem of \citet{Cho94}, a bound for signed series in a norm implies the same bound for the Steinitz problem in that norm. \citet{BN} ask for tight bounds for both problems in the cube and in the Euclidean ball. \citet{Eucl} proved the sharp bound $O(\sqrt m)$ for both problems in the Euclidean ball. \citet{PW} obtained the sharp order $\sqrt m$ for rearrangement in the cube. This does not imply a bound for signed series, where the order is prescribed. For bounds that depend on the length, \citet{Ban12} showed that vectors of Euclidean norm at most one have prefix discrepancy $O(\sqrt{\log(mn)})$ in the infinity norm.

\paragraph{Prefix versions of Beck--Fiala.} For the final sum of vectors with at most $d$ nonzero entries, \citet{BF81} conjectured a bound of $O(\sqrt d)$ for binary vectors. \citet{GFL26} recently proved it, even for entries in $[-1,1]$, through a constant bound for the Koml\'os problem; see also \citet{KL26}. For prefixes, \citet{Kin26} ruled out $O(\sqrt d)$, and \Cref{main} rules out $O(d)$. For prefixes of vectors of $\ell_1$ norm at most one, \citet{CS} ruled out the constant bound conjectured by \citet{BRS24}. Their lower bound is nearly $d$ when the sparsity bound $d$ is a power of two, and \Cref{l1} improves it to nearly $2^{d-1}$. The special case of sparsity two, for which \citet{BRS24} also conjectured a constant bound, was settled by \citet{LR} and \citet{Wang}.

\paragraph{Online discrepancy.} For online signing of vectors of Euclidean norm at most one against an oblivious adversary, \citet{KRR} proved the optimal bound of $O(\sqrt{\log n})$ on all prefixes in the infinity norm. \citet{AA} gave a linear-time algorithm with the same bound. \citet{AT} and \citet{Hmadi} obtained bounds that improve with the sparsity or with an upper bound on the entries, as discussed above.

\paragraph{Multicolor discrepancy.} For online multicolor discrepancy with Euclidean inputs and the infinity norm on the output, \citet{HPVX} obtained a bound of $O(\sqrt{\log n})$ at constant failure probability against an oblivious adversary. For stochastic arrivals, \citet{Weighted} study shares given by fixed weights on the colors.

\section{Model}\label{sec:model}

For $1\le p\le\infty$, let $B_p^m$ be the closed unit ball of the norm $\|\cdot\|_p$ on $\R^m$. In particular, $B_\infty^m=[-1,1]^m$ is the \emph{cube}. The \emph{sparsity} of a vector is the number of its nonzero entries. A \emph{signing} of a sequence $v_1,\ldots,v_n$ is a choice of signs $\eps_1,\ldots,\eps_n\in\{-1,1\}$, and its \emph{signed prefix sums} are $\sum_{i=1}^t\eps_iv_i$ for $1\le t\le n$. We want all of them to have small norm. In $\ell_p$, we use the same norm for the vectors and for the prefix sums, so this is the signed series problem for $B_p^m$.

\paragraph{Online signing.} An oblivious adversary fixes the sequence before the algorithm draws its random bits. The algorithm sees $v_i$ and must choose $\eps_i$ before seeing $v_{i+1}$. For a class of inputs of length $n$, the \emph{online radius} at failure probability $\delta$ is the infimum of the thresholds $R$ for which one randomized rule keeps the norms of all signed prefix sums at most $R$ with probability at least $1-\delta$ on every fixed input. The rule may know the parameters. Our online upper bounds are existence results for randomized rules, and we make no claim about their running time.

\paragraph{Parameters.} We use the convention $1/\infty=0$ and write $x_+=\max\{x,0\}$. For $1\le p\le\infty$, set
\[
 a=m^{(1/p-1/2)_+},\qquad q=\min\{\max\{p,2\},2+\log m\}.
\]
The factor $a$ compares the output norm with the Euclidean norm for $p<2$, since $\|x\|_p\le a\|x\|_2$. For $p>2+\log m$, we have $q=2+\log m$, and the input norm can be replaced by $\ell_q$ at a cost of at most $e$. For online signing with failure probability $\delta$, set $h=\min\{n,\log(2n/\delta)\}$. Unless otherwise specified, logarithms are natural and implicit constants are absolute.

\section{Nearly Tight Prefix Discrepancy in the Cube}\label{sec:cube}

\begin{theorem}[The cube]\label{cube}
There is an absolute constant $C$ such that for every $m,n\ge1$ and all $v_1,\ldots,v_n\in[-1,1]^m$, there are signs $\eps_1,\ldots,\eps_n\in\{-1,1\}$ with
\[
 \max_{1\le t\le n}\left\|\sum_{i=1}^t\eps_i v_i\right\|_\infty
 \le C\sqrt m\log(2m) .
\]
\end{theorem}

The best previous bound independent of $n$ was the $O(m)$ bound of \citet{BG81}. \Cref{cube} is tight up to the logarithmic factor for $n\ge m$. Indeed, let $d$ be the largest power of two at most $m$ and take the columns of a Sylvester Hadamard matrix of order $d$, padded by zeros. By orthogonality every signed endpoint has Euclidean norm $d$ on $d$ coordinates, so its infinity norm is at least $\sqrt d$.

\paragraph{Proof strategy.}
The obstacle in \Cref{cube} is that even an exponentially small error per step may accumulate over an arbitrarily long sequence. We compare a single convex cost before and after the \emph{whole} sequence. The key estimate, proved in \Crefrange{app:start}{repeat}, controls this comparison by induction on the dimension. Here we construct the probability measure for the comparison and turn the resulting strategy into signs.

\subsection{A Comparison for an Entire Sequence}\label{sec:path}

Write $\B$ for the closed Euclidean unit ball. Fix a convex body $S$ and a sequence of steps $v_1,\ldots,v_n$. Starting from $X_0=x$, a player chooses a center $a_i\in[-2,2]$ and an opponent then chooses $s_i\in\{-1,1\}$. The state becomes $X_i=X_{i-1}+(a_i+s_i)v_i$. The player knows the entire sequence and can use all previous choices. For a nonnegative convex Euclidean $1$-Lipschitz function $f$, let $W_f(x)$ be the minimum over strategies of the maximum over opponent decisions of
\[
 \max\left\{ f(X_n),\ \max_{0\le i\le n}\dist(X_i,S+2\B)\right\}.
\]
The distance is Euclidean. The minimum exists by compactness of the finite product of center intervals. The value is nonnegative, convex and Euclidean $1$-Lipschitz in $x$. Indeed, interpolate two strategies on identical opponent histories for convexity, and keep all centers unchanged when comparing two starting points for the Lipschitz bound.

\begin{lemma}[Comparison on a path]\label{path}
Let $2\le r\le 2+\log m$ and $T\ge C_0 m\log(2m)$ for a sufficiently large absolute constant $C_0$. There is a probability measure $\mu$ supported on $S=B B_r^m$, with $B=O(\sqrt{rT})$, such that for every finite sequence satisfying $\|v_i\|_r\le e$ and every $f$ as above,
\begin{equation}\label{chain}
 \int W_f\,d\mu\le\int f\,d\mu+e^{-T/2}.
\end{equation}
\end{lemma}

\begin{proof}
We apply the game estimate of \Cref{game} with no charges. To distinguish the dimension from the size parameter called $m$ in that lemma, set $M=m+\lceil4\sqrt T\rceil$ and use the lemma in dimension $m$ with size parameter $M$. Its center bound is at most $2$, and its required tube lies inside $S+2\B$. We have $M\log M\le T\le M^2/10$ and, for the absolute exponent $C$ in the lemma,
\begin{equation}\label{errsize}
 (3+M^3)\,2M^{C(m+1)}e^{-T}\le e^{-T/2}.
\end{equation}
Indeed $M\log M=O(m\log(2m)+\sqrt T\log(2T))$, by bounding $M$ by a constant times $\max\{m,\sqrt T\}$. Its ratio to $T$ can be made arbitrarily small uniformly in $m$ by increasing $C_0$. This also ensures that $M$ exceeds the size threshold of the lemma.

Use $D=10^{12}$, $B=10\sqrt{DrT}$, and density proportional to $e^{-P(x)}$ on $S$, with
\[
 P(x)=\frac{1}{Dr}\left(\sum_{j=1}^m(x_j^2+m^{-1})^{r/2}\right)^{2/r}.
\]
This is smooth for real $r\ge2$. It is convex since it is a positive multiple of the squared norm of the list of pairs $(x_j,m^{-1/2})$, using $\ell_2$ within pairs and $\ell_r$ across pairs. The triangle inequality for this norm gives $\|x\|_r\le\sqrt{DrP(x)}\le\|x\|_r+1$. On $B/2\le\|x\|_r\le B$ it follows that
\[
 P(x)-P(x/2)\ge\frac{\|x\|_r^2-(\|x\|_r/2+1)^2}{Dr}\ge4T.
\]
Changing variables to $x/2$ bounds the mass of this shell by $2^m e^{-4T}\le e^{-T}$.

For the curvature estimate put $z_j=(x_j^2+m^{-1})^{1/2}$ and $Q=\sum_j z_j^r$. The outer power $Q^{2/r}$ has nonpositive second derivative as a function of $Q$. Using $(z_j^r)''\le r(r-1)z_j^{r-2}$ in coordinate $j$ and then H\"older's inequality yields
\begin{equation}\label{curvature}
 0\le v^\top\nabla^2P(x)v\le\frac{2(r-1)}{Dr}Q^{2/r-1}\sum_j z_j^{r-2}v_j^2\le\frac2D\|v\|_r^2 .
\end{equation}
Thus the directional curvature is at most $2e^2/D<10^{-9}$ on every allowed step. The Euclidean operator norm is at most $2/D$, so $|\nabla P(x)|\le2|x|/D$ by evenness, with $|\cdot|$ denoting Euclidean norm. The diameter of $S$ is at most $2\sqrt m B\le M^3$, using $m\le M$, $r\le2+\log M$, $T\le M^2/10$ and the size threshold. The step lengths are at most $e\sqrt m\le M^2$. At every point of the inner half of $S$, the full neighborhood tested at index zero in \Cref{game} lies in the interior, since its $\ell_r$ radius is at most $300e+10M^{-49}<B/2$. The bounds on the gradient and Hessian there sum to less than $M^{20}$.

Write $\mu f=\int f\,d\mu$ and $\eta=2M^{C(m+1)}e^{-T}$. The lemma gives a set of starts of mass at least $1-\eta$ on which the integral of $W_f-\mu f$ is at most $\eta$. Indeed, on these starts the lemma's strategies incur no distance penalty, and $f$ is nonnegative. At some such start $W_f-\mu f\le2\eta$. By the Lipschitz bound, on the excluded starts in $S$ we have $W_f-\mu f\le2\eta+M^3$. Adding their contribution proves~\labelcref{chain} by~\labelcref{errsize}.
\end{proof}

\subsection{Extracting the Signs}\label{sec:extract}

\begin{proof}[Proof of \Cref{cube}]
Take $r=2+\log m$ and $T=C_0m\log(2m)$ in \Cref{path}. Every cube step has $\ell_r$ norm at most $m^{1/r}\le e$. With $f=0$, some start $x\in S$ admits a strategy that keeps every state in $S+3\B$ against every sequence of opponent decisions.

Place unit probability on the empty history. Suppose a distribution on histories up to time $i-1$ has been chosen. Write $\alpha$ for the mean center at step $i$. By choosing the probability of the opponent's positive sign, the mean coefficient can be any number in $[\alpha-1,\alpha+1]$. This interval contains a sign $\eps_i$ since $|\alpha|\le2$. Choose the probability to give this mean. The extension preserves the distribution of every earlier history. Consequently for all $t$ we have
\[
 \left\|\sum_{i=1}^t\eps_i v_i\right\|_\infty
 \le \|\E X_t-x\|_r\le 2B+3=O(\sqrt m\log(2m)).
\]
The signs are the chosen means, so the conclusion is deterministic.
\end{proof}

\subsection{Extension to \texorpdfstring{$\ell_p$}{lp} Norms}\label{sec:lp}

The same argument applies when both the vectors and the prefix sums are measured in $\ell_p$ for $p>2$. Recall the parameters $a$ and $q$ from \Cref{sec:model}. \citet{BN} also discuss a related question with Euclidean inputs and $\ell_p$ outputs. The distinction matters for $p>2$.

\begin{corollary}[$\ell_p$ norms]\label{offline}
For $1\le p\le\infty$, every finite sequence of vectors in $B_p^m$ has a signing for which the $\ell_p$ norms of all signed prefix sums are
\[
 \begin{cases}
 O(m^{1/p}),&1\le p\le2,\\
 O\!\left(\sqrt{qm\log(2m)}\right),&2<p\le\infty.
 \end{cases}
\]
For $n\ge m$, the worst-case lower bound over sequences of $n$ vectors is $\Omega(a\sqrt m)$.
\end{corollary}

For $p\le2$, the bound and its sharpness are due to \citet{Eucl}, and we include the short derivation. For $p>2$, they also obtain $O(m^{1-1/p})$, which is better than our bound when $p$ is sufficiently close to $2$.

\begin{proof}
For $p\le2$ the upper bound follows directly from the Euclidean signed series theorem of \citet{Eucl}, which gives signed prefix sums of Euclidean norm $O(\sqrt m)$ for vectors in the Euclidean unit ball. Each input has Euclidean norm at most one and $\|x\|_p\le a\|x\|_2$. For $p>2$, each step has $\ell_q$ norm at most $e$ and $\|x\|_p\le\|x\|_q$. Apply \Cref{path} with $r=q$ and repeat \Cref{sec:extract} in $\ell_q$.

For $p\le2$ the $m$ coordinate vectors force $m^{1/p}$. For $p\ge2$, scale the Hadamard columns from \Cref{sec:cube} by $d^{-1/p}$. The signed sum has Euclidean norm $d^{1-1/p}$, so its $p$-norm is at least $d^{1/p-1/2}d^{1-1/p}=\sqrt d$. Pad either example with zeros as needed.
\end{proof}

\section{An Exponential Lower Bound for Prefix Beck--Fiala}\label{sec:exp}

\begin{theorem}\label{main}
For every integer $d\ge2$, there are vectors $v_1,\ldots,v_n\in\{0,1\}^m$, each with exactly $d$ ones, such that every choice of signs $\eps_1,\ldots,\eps_n\in\{-1,1\}$ satisfies
\[
\max_{1\le t\le n}\left\|\sum_{i=1}^t\eps_iv_i\right\|_\infty\ \ge\ 2^{d-4}.
\]
\end{theorem}

This answers the question of \citet{BJMSS22} in the negative, since the lower bound is not $O(d)$. In fact, we prove that for all real multipliers $c_1,\ldots,c_n$ of absolute value at least one, some prefix sum $\sum_{i\le t}c_iv_i$ has infinity norm at least $2^{d-4}$. The dimension $m$ and the length $n$ depend on $d$. Whether the prefix discrepancy can grow without bound for a \emph{fixed} $d$ remains a separate question.

\paragraph{Idea.} We use the nested construction of \citet{Kin26} and the asymmetric lift of \citet{CS}. Up to a scaling factor of $1+b$, the asymmetric lift replaces an entry $z$ by $(bz,-z)$ for a small $b>0$. The quantity $x+by$ on the corresponding pair of coordinates is unchanged by every such increment. Repeatedly using this lift can nearly double the lower bound at the cost of doubling the sparsity.

We arrange for every column to have a single entry of magnitude one. We keep both coordinates of the lift only for that entry. For each other entry we keep just $(0,-z)$, so the sparsity increases by one. This introduces an error in $x+by$ that could accumulate over arbitrarily many columns. To bound the error we use the conclusion we want to contradict. If all prefixes of our final binary matrix were small, then in each row the increments of each earlier magnitude would have small partial sums even after division by that magnitude. We preserve exactly the constraints we need for this argument throughout each doubling of the lower bound.

\subsection{The Construction}\label{sec:construction}

Put $k=d-1$, $C=2^k$, and let $b_1,\ldots,b_k$ be distinct positive rational numbers with sum $\sigma\le 1/(16C)$. A word is a finite sequence of columns. A word at level $j$ has one entry of magnitude one per column, at most one entry of magnitude $b_i$ per column for each $1\le i\le j$, and all other entries zero. For a row $r$ of a word $A$ and $1\le i\le j$, consider the scalar partial sums
\[
P_{r,i}(t)=\sum_{\substack{s\le t\\|A_{rs}|=b_i}}c_s A_{rs}/b_i.
\]
We call these the normalized partial sums of the stream of magnitude $b_i$ in row $r$. The constraint on this stream requires its normalized partial sums to have range at most $C$, including the empty prefix. If the constraint holds on a word it holds on every contiguous subword.

Write $R_I(A)\ge a$ if every real coefficient sequence with all magnitudes at least one and all streams at levels in $I$ constrained has, from every initial offset, a prefix, possibly empty, of infinity norm at least $a$. The property equivalently forces some row of range at least $2a$ since translating each row by the negative midpoint of its range minimizes its maximum absolute value. The initial word $B_0=(1)$ has $R_{\emptyset}(B_0)\ge 1/2$.

\begin{lemma}[Truncated composition]\label{lift} Fix a level $j\ge1$, put $b=b_j$ and $I=\{1,\ldots,j-1\}$. Suppose $A$ is a level $j$ word and $B$ is a level $j-1$ word with $R_I(A)\ge a$ and $R_I(B)\ge q$. For $a>bC\sigma$, there exists a level $j$ word $F$ satisfying $R_I(F)\ge \frac{a+2bq-bC\sigma}{1+b}$.
\end{lemma}

\begin{proof}
Write $u,w$ for the respective numbers of rows and $N,M$ for the lengths. Use coordinate pairs $(x_{ir},y_{ir})$ indexed by $1\le i\le w$, $1\le r\le u$. An original letter $O_{it}$ places column $t$ of $A$ on the $x$ rows of layer $i$. For each $\rho\in\{1,\ldots,u\}^w$, a detector word $D_\rho$ of length $M$ places entry $z=B_{it}$ at step $t$ on the pair $(i,\rho_i)$, lifted to $(bz,-z)$ if $|z|=1$ and $(0,-z)$ otherwise. Unmentioned entries are zero. Concatenate all $D_\rho$ in any fixed order as $W_{w+1}$. Recursively for $i=w,\ldots,1$ put
\[
W_i=W_{i+1}O_{i1}W_{i+1}O_{i2}\cdots O_{iN}W_{i+1}
\]
and take $F=W_1$. The claimed entry property follows since the detector places a magnitude $b$ only for the unique unit entry of a column of $B$.

Each occurrence of a column has its own multiplier. Consider any trajectory with all multiplier magnitudes at least one satisfying the stream constraints in $I$. Set $h=x+by$ in each pair. A detector leaves $h$ fixed on its unit entries. Its cumulative change in $h$ from the other entries on any interval is at most $bC\sigma$ in absolute value. Indeed the original columns never use $y$, so on $(s,t]$ the change due to the detector columns is exactly $b\sum_{\ell\in I} b_\ell(P_{y,\ell}(t)-P_{y,\ell}(s))$.

In an occurrence of $W_i$, the original letters on layer $i$ yield a coefficient sequence for $A$ satisfying the stream constraints in $I$. Indeed the only other increments of these $x$ rows have the fresh magnitude $b$. Thus the vector of $h$ values at entry to the occurrence, advanced only by those original letters, has some coordinate $r_i$ of magnitude at least $a$ at some child. The actual $h_{i,r_i}$ has magnitude at least $a-bC\sigma$ throughout that child. Descend successively into these children to find an occurrence of $W_{w+1}$ where all selected coordinates satisfy this bound.

In the detector indexed by $\rho_i=r_i$, the selected $y$ coordinates trace a translate of a trajectory of $-B$ whose streams in $I$ obey the constraints. Some selected $y$ therefore has range at least $2q$. In this pair, after negation if needed, $h\ge a-bC\sigma$ throughout the detector, since its comparison value was fixed throughout the child. If the largest absolute value of any coordinate is $D$, then $(a-bC\sigma-D)/b\le y\le D$. The range bound gives the claimed inequality.
\end{proof}

\begin{proof}[Proof of \Cref{main}]
We prove the bound for all real multipliers of absolute value at least one. For $j=1,\ldots,k$, put $b=b_j$ and $I=\{1,\ldots,j-1\}$. Fix $B=B_{j-1}$ with $R_I(B)\ge q$. Start at $A=B$ and repeatedly replace $A$ by the composition. Throughout this iteration only the old streams in $I$ are constrained. With $a_0=q$, the guaranteed radii are $a_L=(2q-C\sigma)+(C\sigma-q)(1+b)^{-L}$.
If $q\ge1/2$, choose a finite $L$ with $(q-C\sigma)(1+b)^{-L}\le 1/16$. The new word $B_j$ has $R_{\{1,\ldots,j\}}(B_j)\ge 2q-1/8$, since imposing the extra stream constraint only restricts the coefficients. Starting at $q=1/2$ gives at least $3\cdot 2^j/8+1/8$ at level $j$ by induction. In particular all applications have $a>bC\sigma$.

Split each row of $B_k$ according to sign and magnitude of its nonzero entries, replacing each nonzero by a single $1$ in the corresponding new row. This creates at most $k+1=d$ ones per column. Suppose some allowed coefficients keep every binary prefix below $C/8$ in absolute value. Every normalized stream, being the difference of two binary row trajectories (with an absent row interpreted as zero), has range at most $C/2$. Thus the already proved lower bound forces a prefix of $B_k$ of norm at least $3C/8$. But each row is reconstructed with total absolute coefficient at most $2(1+\sigma)$ from the binary rows. Its prefix discrepancy is below $2(1+\sigma)C/8<3C/8$, a contradiction. Finally, pad each column to exactly $d$ ones using new rows private to that column. The earlier coordinates still yield the bound $C/8=2^{d-4}$.
\end{proof}

\subsection{Columns of Bounded \texorpdfstring{$\ell_1$}{l1} Norm}\label{sec:l1}

The same argument gives a stronger conclusion for real columns. The total magnitude of the small entries can be made arbitrarily small, uniformly over all columns.

\begin{theorem}\label{l1}
For every integer $d\ge1$ and every $0<\eta<1$, there are vectors $v_1,\ldots,v_n\in\R^m$, each with at most $d$ nonzero entries and $\ell_1$ norm at most one, such that every choice of signs has a signed prefix sum of infinity norm at least $(1-\eta)2^{d-1}$.
\end{theorem}

For comparison, \citet{CS} obtain $(1-\eta)d$ under the same constraints when $d$ is a power of two. In our construction, every vector also has an entry of magnitude at least $1-\eta$. If all entries must be nonnegative, the same conclusion holds with half the bound on the discrepancy. The proof below includes both of these additions.

\begin{proof}
Set $k=d-1$, $\delta=\eta/16$, and $w=\delta/(k+1)$. Use the construction of \Cref{sec:construction} with two changes. First, restrict the multipliers throughout the construction to signs. Second, attach to each column a number $\lambda$ equal to $1$ or $1-\delta$. The unit entry has magnitude $\lambda$ and each other nonzero has magnitude $b_i\lambda$ for its index $i$. The number $\lambda$ is inherited from the original column in either lift. For a stream of index $i$, divide the corresponding entries by $b_i$, retaining the factor $\lambda$ in the normalized partial sums.

Choose a stream range bound $C_* = 2^{k+2}/w$ in place of $C$, and distinct $0<b_i<1/4$ with $\sigma=\sum_{i=1}^k b_i\le\delta/C_*$. Start from a scalar word repeating $1,1-\delta$ more than $2/\delta$ times. If two adjacent signs agree, their two steps give range at least $2-2\delta$. Otherwise the signs alternate and the absolute total exceeds two. This gives $q_0=1-\delta$ as a starting radius.

In \Cref{lift}, lift the designated unit entry $z$ to $(bz,-z)$, regardless of its $\lambda$, and every other entry to $(0,-z)$. The identity for the change in $h$ on an interval still holds, since the normalized streams retain their column factors. The old streams in the original columns are still unaffected by the new detector entries. Thus the same proof gives the recurrence with $C_*\sigma$ in place of $C\sigma$. At each level use sufficiently many iterations that $(q-C_*\sigma)(1+b)^{-L}\le\delta$. After imposing the new constraint the radius is at least $2q-2\delta$. Consequently the final word forces radius at least $(1-3\delta)2^k$ under all the stream constraints.

Now separate each row into a primary row retaining just its unit entries, and one row per index $i$ retaining just the entries of its stream multiplied by $w/b_i$. Preserve all signs and divide the whole matrix by $1+kw$. Each column has $\ell_1$ norm at most $\lambda$ and at most $1+k$ nonzeros. Its primary entry has magnitude at least $(1-\delta)/(1+\delta)\ge 1-\eta$.

If all signed prefixes of this new matrix had infinity norm less than $(1-\eta)2^k$, each normalized stream of the previous word would have range at most $2(1+kw)2^k/w\le C_*$. Its forced radius therefore applies. On the other hand, reconstructing each old row from the new ones multiplies the bound by at most $(1+kw)(1+\sigma/w)\le(1+\delta)^2$. Since $(1-\eta)(1+\delta)^2<1-3\delta$, this contradicts the forced radius, applied with zero initial offset. Finally, for nonnegative entries split each row into its positive and negative parts and take absolute values. This preserves the support size and the norm of each column, and reconstruction costs at most a factor of two.
\end{proof}

\section{Optimal Online Signing}\label{sec:online}

We now consider the online model of \Cref{sec:model}. Recall that $h=\min\{n,\log(2n/\delta)\}$ and that $a$ and $q$ depend on $m$ and $p$.

\begin{theorem}[The online cube]\label{cubeonline}
For $n\ge m\ge2$ and $0<\delta\le1/4$, the online radius in the cube is
\[
 \Theta\!\left(\sqrt{m+\log(2m)\min\{n,\log(2n/\delta)\}}\right).
\]
\end{theorem}

\Cref{cubeonline} follows by taking $p=\infty$ in \Cref{online} below. For constant $\delta$, the $O(\sqrt m)$ upper bound was already obtained by \citet{AT} for $n=m$, resolving a conjecture of \citet{KRR}, and by \citet{Hmadi} for $\log(2n)\le cm/\log^2(em)$. At failure probability $1/4$, \Cref{cubeonline} identifies how far this radius persists for $n\ge m$, namely as long as $\log(2n)=O(m/\log(2m))$. Since a successful run supplies an offline signing, the offline order is $\Theta(\sqrt m)$ throughout this range. The online lower bound cannot rule out the same offline order for every length.

\begin{theorem}[Online signing in $\ell_p$]\label{online}
For $1\le p\le\infty$, $n\ge m\ge2$ and $0<\delta\le1/4$, the online radius in $B_p^m$ with the output measured in $\ell_p$ is
\begin{equation}\label{optimal}
 \Theta\!\left(a\sqrt{m+q h}\right),\qquad
 h=\min\{n,\log(2n/\delta)\}.
\end{equation}
\end{theorem}

The upper bounds in \Cref{cubeonline,online} hold for all $m,n\ge1$. When $m=1$, always taking the sign opposing the current sum keeps every prefix in $[-1,1]$. At constant failure probability the length term for $2\le p\le2+\log m$ grows as $\sqrt{p\log(2n)}$. Obtaining this dependence while keeping the dimension term at $\sqrt m$ requires two estimates. We use a product density to put substantial probability in a small ball. We then modify the density by a convex function that controls the cost of truncating it.

\subsection{A Stationary Process for Choosing Signs}\label{sec:coupling}

We use the coupling of \citet{AA} in the form used by \citet{AT} and \citet{Hmadi}. Let $\mu$ have density $f$ positive on the interior of an origin-symmetric compact convex body $S$ and zero elsewhere. Write $P=-\log f$ in the interior. For each fixed $v$ suppose that except on a set of $\mu$-probability at most $\eta$, the two translates $x\pm v$ are interior and
\begin{equation}\label{good}
 P(x+v)+P(x-v)-2P(x)\le 2\log 2 .
\end{equation}
There is one online rule that keeps all signed sums in $6S$ with failure probability at most $3n\eta$ on every fixed sequence of $n$ such steps.

For clarity, a single walk from $x$ moves by $\pm v$ with probabilities $p^\pm=\min\{1,f(x\pm v)/f(x)\}/3$ and otherwise stays. Detailed balance preserves $\mu$. At good points $p^++p^-\ge1/3$ by~\labelcref{good} and the arithmetic-geometric mean inequality, treating a ratio at least one separately. Three walks can then be coupled so that the sum of their move coefficients is a sign. To see this, each pair $(p^+,p^-)$ is a mixture of $(1,0),(0,1),(1,1)$ divided by three. Sample these types first. If $j$ walks have the third type, give probability $j/6$ to moving all three. For $j=1$ choose the free sign so the three signs are mixed. For $j=2$ choose opposite free signs. For $j=3$ choose uniformly among the six mixed triples. These moves use no more than the allowed probability for any individual signed move. The remaining marginal probabilities sum to $1-j/6$, so allocate them to singleton moves.

Start the walks with marginal law $\mu$. If any test fails, declare failure, output arbitrary signs from then on and continue the walks using their own transitions. Their individual laws remain $\mu$ for any fixed stream, giving the claimed union bound. Before failure the signed sums are sums of the three displacements, hence belong to $6S$. This argument uses only the current vector and the private states.

\subsection{A Convex Function from Short Random Walks}\label{sec:walk}

Write $X$ for the output normed space, $K$ for its unit ball, and $\mathcal V\subseteq K$ for the set of allowed steps. Here $\mathcal V=K=B_p^m$, and in \Cref{sec:sparse} the steps obey an additional constraint. In both cases $\mathcal V$ is symmetric, contains zero and contains a unit vector. For a positive integer $H$, define
\[
 A_H=\sup \E\left\|\sum_{i=1}^{H}\sigma_i w_i(\sigma_1,\ldots,\sigma_{i-1})\right\|_X ,
\]
where $\sigma_i$ are independent fair signs and $w_i$ take values in $\mathcal V$. The directions may depend on earlier signs. Since one can append zeros, $A_H$ is nondecreasing and $A_H\ge1$.

\begin{lemma}\label{bell}
For every positive integer $H$ there is an even convex $1$-Lipschitz function $F$ in the $X$ norm such that
\[
 \|x\|_X\le F(x)\le\|x\|_X+A_H,\qquad
 F(x+v)+F(x-v)-2F(x)\le 2A_H/H\quad(v\in\mathcal V).
\]
\end{lemma}
\begin{proof}
Let $F_j(x)$ be the supremum defining $A_j$ with initial point $x$ inside the norm, and $F_0(x)=\|x\|_X$. These functions are even by symmetry and convex and Lipschitz by taking a supremum. They lie between $\|x\|_X$ and $\|x\|_X+A_j$. Choosing $v$ first and then continuing separately gives $(F_j(x+v)+F_j(x-v))/2\le F_{j+1}(x)$. Take $F=H^{-1}\sum_{j=0}^{H-1}F_j$ and average these inequalities. The average right side minus $F(x)$ is $(F_H(x)-F_0(x))/H\le A_H/H$.
\end{proof}

\paragraph{A first upper bound.}
In dimension $m$ the coupling gives an online bound $O(A_H)$ with $H=\lceil m+\log(6n/\delta)\rceil$. Indeed use $P=HF/(8A_H)$ up to an additive constant on $S=256 A_H K$. The second difference is at most $1/4$. On the outer half of $S$, $P(x)-P(x/2)\ge H(64-1)/8$. Integration under $x\mapsto x/2$ bounds its mass by $2^m e^{-7H}$. Every other point has both translates interior. Apply the stationary coupling.

Passing to the span of the allowed steps replaces $m$ by its dimension. We will also use two elementary properties of $A_H$. First, $A_{s+t}\le A_s+A_t$ by conditioning on the first $s$ signs and applying the triangle inequality. Second, passing from $\mathcal V$ to its convex hull does not change $A_H$. For a fixed decision tree, independently replace each vector at each node by a random vector in $\mathcal V$ with that mean. Conditional on the signs, Jensen's inequality bounds the original norm by the expected norm after replacement. Fixing all the replacements gives an admissible decision tree.

We record useful estimates for $A_H$. In a Euclidean unit ball $A_H\le\sqrt H$ by orthogonality of martingale differences. For $1\le p\le2$, a unit $\ell_p$ step has Euclidean norm at most one and the output loses the factor $a$. For $2\le p<\infty$ one has $A_H\le\sqrt{(p-1)H}$ in the unit $\ell_p$ ball. In fact for $x\ne0$ the directional second derivative of $\|x\|_p^2$ is at most
\[
 2(p-1)\|x\|_p^{2-p}\sum_i |x_i|^{p-2}v_i^2
 \le 2(p-1)\|v\|_p^2 .
\]
The omitted term is nonpositive, and the last inequality is H\"older's. On a line through the origin the squared norm is quadratic in the line parameter. Integrating gives $(\|x+v\|_p^2+\|x-v\|_p^2)/2\le\|x\|_p^2+(p-1)\|v\|_p^2$. Conditioning at each step and using Jensen's inequality proves the estimate. The same calculation gives a deterministic online bound $\sqrt{(p-1)n}$ by taking the better sign. When $p>2+\log m$, pass to exponent $2+\log m$, losing at most a factor $e$ on inputs and no factor on outputs. Consequently $A_H\le C a\sqrt{qH}$ and a deterministic online rule always achieves $C a\sqrt{qn}$.

\subsection{A Product Density with a Convex Correction}\label{sec:sharp}

The preceding construction gives $\sqrt{qm}$ in place of $\sqrt m$ when $p\ge2$. To remove this loss we use a product law to control the typical radius. A second term in the potential suppresses the remaining tail. The two estimates concern different terms of the same density.

Fix $H=\lceil\log(6n/\delta)\rceil$. Suppose $B\ge A_H$, and let $\pi$ be a base law on the whole space with positive density proportional to $e^{-P_0}$. Suppose for an absolute $D\ge1$ that $\pi\{\|x\|_X\le D B\}\ge1/2$. With $F$ from \Cref{bell}, use the potential and support
\begin{equation}\label{hybrid}
 P=P_0+\frac{H F}{8B},\qquad S=(D+100)B K.
\end{equation}
The normalizer of $\mathbf 1_S\exp(-HF/(8B))$ relative to $\pi$ is at least $e^{-(D+1)H/8}/2$. The new mass of $\|x\|_X>(D+50)B$ is at most $2e^{-49H/8}$. On the remaining points both translates by an allowed step are interior. The second difference of the added term is at most $1/4$. Thus it suffices to bound the second difference of $P_0$ by one, for each fixed allowed step, except on a set of $\pi$-probability at most $e^{-JH}$ where $J=D+20$. After dividing by the lower bound on the normalizer and adding the tail $2e^{-49H/8}$, the exceptional mass is at most $e^{-H}$, and $1+1/4<2\log 2$. The stationary coupling then gives $O(B)$ with failure probability at most $\delta$.

\paragraph{The product density.}
For an integer $k\ge1$ set $U(t)=\sum_{i=1}^k t^{2i}$ and let $s=(s_1,\ldots,s_m)$ have independent coordinates with density proportional to $e^{-U(t)}$. The one-coordinate normalizer is bounded above and below by absolute positive constants, using $U(t)\ge t^2$ and integration on $[-1/2,1/2]$. We use two elementary estimates.

First, for $8\le p<\infty$ and $k=\lceil\log p\rceil$ set $\rho=p/(p-2)$ and
\[
 W(t)=\min\{(1+U(t))^3,\ k^2(1+U(t))^{1-2/p}\}.
\]
For the sparse problem we use the same formula with $p=\infty$, $\rho=1$ and arbitrary $k\ge1$. In both versions,
\begin{equation}\label{prod}
 U''(t)\le C W(t),\qquad Z(t)=W(t)^\rho\le k^{2\rho}(1+U(t)),\qquad
 \E[Z(s_1)e^{Z(s_1)/(2k^{2\rho})}]\le C.
\end{equation}
Indeed the coefficient of $t^{2i-2}$ in $(1+U)^3$ is $i(i+1)/2$ for $1\le i\le k$. For $|t|\ge1/2$ use $U''(t)\le4k^2U(t)/t^2$. In the finite $p$ case $(1+U(t))^{2/p}\le C t^2$ there because $2k\le p$. On $|t|\le1/2$ a differentiated geometric series bounds $U''$. Finally $Z(t)\le(1+U(t))^4$ since $\rho\le4/3$, so the integrand including the density is bounded by $C(1+U)^4 e^{-U/2}\le C'e^{-t^2/4}$. The same estimates give $U''(t+h)\le C W(t)$ for $|h|\le 1/(10k)$. On $|t|\le1/2$ the series is still bounded and elsewhere the individual powers increase by at most $(1+1/(5k))^{2k}$.

Second, for fixed $0\le c_i\le1$,
\begin{equation}\label{weighted}
 \Prob\left\{\sum_i c_i Z(s_i)>C\sum_i c_i+2J k^{2\rho}H\right\}\le e^{-JH}.
\end{equation}
To see this, use $e^z\le1+ze^z$ for $z\ge0$ and~\labelcref{prod} to bound the exponential moment of each summand at parameter $1/(2k^{2\rho})$ by $\exp(C c_i/(2k^{2\rho}))$. Multiply and apply Markov's inequality.

\paragraph{Proof of the online upper bound.}
For $p\le2$ the Euclidean estimate in \Cref{sec:walk} gives $O(a\sqrt{m+H})$. For $2\le p\le8$ the same section gives $O(\sqrt{m+H})$ in the given norm. It remains to consider $8<p\le2+\log m$, using the earlier change of exponent for larger $p$.

Put $B=C_*\sqrt{m+pH}$ with $C_*$ a sufficiently large absolute constant. For the base law in~\labelcref{hybrid} take $x=B m^{-1/p}s$ with the first version of~\labelcref{prod}. Thus $P_0(x)=\sum_i U(s_i)$. One has $\E|s_i|^p\le C^p$, since
\[
 \sup_t |t|^p e^{-|t|^{2k}/2}=(p/(ek))^{p/(2k)}\le e^{p/2}
\]
and $e^{-U/2}$ has bounded integral. Markov's inequality for $\sum_i |s_i|^p$ gives the required inner mass with an absolute $D$. Fix $J$ accordingly.

For $\|v\|_p\le1$, along $x+tv$ for $|t|\le1$ each scaled coordinate changes by at most $m^{1/p}/B\le1/(10k)$ after increasing $C_*$. This uses $k\le1+\log(2+\log m)$ and $p>8$. By~\labelcref{weighted} with all weights one, except with probability $e^{-JH}$ one has $\sum_i Z(s_i)\le C'(m+pH)$, using $k^{2\rho}\le C p$. Throughout the segment the directional Hessian of the product part is at most
\[
 \frac{C m^{2/p}}{B^2}\sum_i v_i^2 W(s_i)
 \le\frac{C m^{2/p}}{B^2}\left(\sum_i Z(s_i)\right)^{1/\rho}
 \le \frac{C''}{C_*^2}.
\]
Here $1/\rho+2/p=1$. Choose $C_*$ large enough to bound this by one and to ensure $B\ge A_H$. The central second difference is the integral of this derivative against $(1-|t|)_+$. This verifies all conditions for~\labelcref{hybrid}, proving the bound $O(a\sqrt{m+q\log(2n/\delta)})$ on fixed inputs.

Taking the better of this guarantee and the deterministic $O(a\sqrt{qn})$ estimate of \Cref{sec:walk} gives the upper bound in~\labelcref{optimal}.

\subsection{A Matching Lower Bound on a Fixed Input}\label{sec:lower}

First allow the next vector to depend on the preceding signs. We then use the hidden signs argument of \citet{KRR} to construct an input fixed in advance.

\begin{lemma}\label{force}
For $m\ge2$ and $l\ge1$ there is a rule choosing $l$ steps in $B_p^m$ using only preceding signs for which every signing has final $p$-norm at least
\[
 c\begin{cases}
 \min\{l,\sqrt{q l}\},&2\le p\le\infty,\\
 \min\{l^{1/p},a\sqrt l\},&1\le p<2 .
 \end{cases}
\]
\end{lemma}

\begin{proof}
For $p\ge2$ choose $d=\min\{m,\lfloor e^p\rfloor\}$, with $d=m$ for $p=\infty$. We have $\log d\ge c q$ and $d^{-1/p}\ge e^{-1}$. We can therefore use cube steps in these $d$ coordinates and scale by $d^{-1/p}$. When $d<16$, choose Euclidean unit steps in a coordinate plane perpendicular to the current sum. The Euclidean length then reaches $\sqrt l$, so the infinity norm is at least $\sqrt{l/2}$. For $d\ge16$ and $l<\log d$ use a matrix containing all $2^l\le d$ sign rows, padding by zeros. Its signed endpoint has a coordinate of magnitude $l$.

It remains to treat $d\ge16$ and $l\ge\log d$. Take $\lambda=\sqrt{(\log d)/l}\le1$ and $R_0=\sqrt{l\log d}/32$. Until the current unscaled sum $y$ reaches infinity norm $R_0$, choose a vertex $v$ of the intersection of the cube with $\sum_i v_i\sinh(\lambda y_i)=0$. At least $d-1$ coordinates have absolute value one, since two interior coordinates would permit a two-sided perturbation. After reaching the threshold use zero steps. While below the threshold, for either sign,
\[
 \sum_i\cosh(\lambda(y_i\pm v_i))
 \ge \sum_i\cosh(\lambda y_i)+\frac{\lambda^2}{4}\sum_i v_i^2\cosh(\lambda y_i)
 \ge (1+\lambda^2/8)\sum_i\cosh(\lambda y_i).
\]
The first inequality uses the defining hyperplane and $e^t\ge1+t+t^2/4$ on $[-1,1]$. The latter follows from the quadratic Taylor polynomial for $t\ge0$ and from the cubic Taylor polynomial with nonnegative remainder for $t<0$. The second loses at most $d^{1/32}$ from a sum at least $d$. Without a crossing the final sum of hyperbolic cosines would be at least $d\exp(l\lambda^2/16)=d^{1+1/16}$ and at most $d^{1+1/32}$.

For $p\le2$ and $l\le m$ use distinct basis vectors. For $l>m$ distribute the steps as evenly as possible over $\lfloor m/2\rfloor$ disjoint coordinate planes. In each plane choose a perpendicular Euclidean step of length $1/\sqrt2$, which has $p$-norm at most one. The final Euclidean length in each plane is at least $c\sqrt{l/m}$. Taking the $p$-sum over the planes proves the lemma.
\end{proof}

\begin{proof}[Proof of the lower bound in \Cref{online}]
The examples in \Cref{offline} force $a\sqrt m$ up to constants. For the length term use blocks of size $l=\max\{1,\lfloor h/4\rfloor\}$ with $h$ from~\labelcref{optimal}. Thus $l$ is within an absolute factor of $h$. Generate each of the $\lfloor n/l\rfloor$ blocks independently by running \Cref{force} on $l$ independent fair signs. Use zero steps for the remainder. The online rule receives the vectors alone.

Fix the rule's random tape. Even conditional on earlier blocks, the probability it matches every hidden sign of the next block is $2^{-l}$. At each step the rule's output is determined by the preceding hidden signs and the tape, leaving the current hidden sign fair. If $h<4$, one block already matches with probability $1/2$. If $h\ge4$, then
\[
 \lfloor n/l\rfloor 2^{-l}\ge \frac{2n}{h}e^{-h/4}
 \ge \delta\frac{e^{3h/4}}h\ge 2\delta.
\]
Here $h\le\log(2n/\delta)$, and $e^{3h/4}/h$ is increasing for $h\ge4$. The probability of no match is $(1-2^{-l})^{\lfloor n/l\rfloor}\le\exp(-\lfloor n/l\rfloor 2^{-l})$. Thus a match occurs with probability at least $1-e^{-2\delta}>\delta$ in this case. On a match at least one prefix at the block boundaries has norm at least half the forced displacement. Averaging over input sequences gives a fixed sequence with probability greater than $\delta$ of reaching this threshold.

When $p\ge2$, the lemma gives order $\sqrt{q l}$ for $l\ge q$. For $l<q$ the length term is covered by the fixed example since $q^2=O(m)$. When $p\le2$, the lemma gives order $a\sqrt l$ for $l\ge m$, and the fixed example covers $l<m$. Taking the larger of the lower bounds proves~\labelcref{optimal}.
\end{proof}

\section{Online Beck--Fiala}\label{sec:sparse}

How sparse can the vectors be while still admitting an online bound of order $\sqrt d$, where $d$ bounds the number of nonzero entries per vector? \citet{AT} proved this bound down to nearly logarithmic sparsity. \citet{Hmadi} obtained failure probability at most $Cn\exp(-cd/\log^2(ed))$ independently of $m$. As \citet{AT} observe, a lower bound of \citet{KRR} for two-dimensional vectors shows that $2\le d=o(\log n)$ is insufficient.

\begin{theorem}[Online Beck--Fiala]\label{sparse}
Let $2\le d\le m$ be an integer. For $0<\delta\le1/4$ put $h=\min\{n,\log(2n/\delta)\}$. For the class of inputs satisfying $\|v_i\|_\infty\le1$ and $\|v_i\|_2\le\sqrt d$, the online radius in the infinity norm is
\begin{equation}\label{sparseup}
 O\!\left(\sqrt{d+h\left(\log(2d)+(\log\log(e^2m))^2\right)}\right).
\end{equation}
For $n\ge d$, it is $\Omega(\sqrt{d+h\log(2d)})$, even when each input vector has at most $d$ nonzero entries. For $n\ge d$ and binary vectors with at most $d$ ones, it is $\Omega(\sqrt{d+\min\{h,d\}\log(2d)})$.
\end{theorem}

For $n\ge d$ and $m\le\exp(\exp(\sqrt{\log(ed)}))$, the real-vector bounds match. As $d\to\infty$ in this range, a radius of order $\sqrt d$ is possible exactly when $\log(2n/\delta)=O(d/\log(2d))$. Necessity holds for every $m\ge d$ even on binary inputs, since $\min\{h,d\}=O(d/\log(2d))$ forces $h<d\le n$ eventually. For constant failure probability this gives the threshold $d=\Omega(\log n\log\log n)$ by monotonicity of $d/\log(2d)$. Whether the threshold suffices for arbitrary $m$ remains open.

\begin{proof}
We first bound $A_H$ for the indicated input set with output norm $\ell_\infty$. For a random signed step at a sum $y$ use the function $G(y)=\sum_i(\cosh(\lambda y_i)-1)$. Since $\cosh(\lambda t)-1\le t^2(\cosh\lambda-1)$ for $|t|\le1$ by the power series,
\[
 \E_\sigma G(y+\sigma v)\le G(y)+(\cosh\lambda-1)(d+G(y)).
\]
Here $\sum_i v_i^2\cosh(\lambda y_i)\le d+G(y)$ follows from the two input constraints. Since $\cosh\lambda\le e^{\lambda^2/2}$ by the power series, iteration from zero gives $\E G(y_H)\le d(e^{H\lambda^2/2}-1)$. Apply Jensen's inequality to $\lambda\|y\|_\infty\le\log(2(1+G(y)))$. Choosing $\lambda=\sqrt{\log(2d)/H}$ gives $A_H\le C\sqrt{H\log(2d)}$. With $H=n$, choosing the better sign at each step in the same recurrence bounds every prefix deterministically by $C\sqrt{n\log(2d)}$.

For the product density set $k=\lceil2\log\log(e^2m)\rceil$ and $H=\lceil\log(6n/\delta)\rceil$. Use the second version of~\labelcref{prod} with $x=B s$, where $B=C_*\sqrt{d+H(\log(2d)+k^2)}$. This base law puts mass at least $1/2$ on $\|x\|_\infty\le D B$ for an absolute $D$. Indeed the mass outside is at most $Cm\exp(-D^{2k}/2)$ by $U(t)\ge |t|^{2k}$ and $U(t)\ge t^2$, and the stated choice of $k$ makes this small for large $m$ already with $D=2$. Increase $D$ for bounded $m$. For any fixed allowed $v$, use $c_i=v_i^2$ in~\labelcref{weighted}. The directional second derivative of $P_0$ along $x+tv$, $|t|\le1$, is at most $C(d+2J k^2 H)/B^2$ outside the indicated exceptional set, since $1/B\le 1/(10k)$. Choosing $C_*$ sufficiently large verifies~\labelcref{hybrid}. The stationary coupling and the deterministic bound just proved yield~\labelcref{sparseup} by taking the better guarantee. For the real-vector lower bound take the $d$-dimensional cube in the first $d$ coordinates and apply \Cref{cubeonline}.

\paragraph{Binary inputs.}
Put $b=d-1$. Encode $v\in\{-1,1\}^b$ by the binary column $((\mathbf1+v)/2,1)$, padded with zeros to dimension $m$, and encode a zero step by zero. The linear map $z\mapsto(2z_j-z_d)_{j=1}^b$ recovers the original vector and increases the infinity norm by at most a factor of three. Applying this encoding to the columns of a Hadamard matrix of the largest power-of-two order at most $b$, repeating rows to obtain $b$ rows, gives the $\Omega(\sqrt d)$ term. This suffices for bounded $d$.

For large $d$, take $l=\max\{1,\lfloor\min\{h,d\}/4\rfloor\}$ in the hidden signs argument of \Cref{sec:lower}. Shortening the block can only increase $\lfloor n/l\rfloor 2^{-l}$, so the same match probability bound holds. For $l<\log b$ the fixed term suffices by $\log^2(2d)=O(d)$. Otherwise take $\lambda=\sqrt{(\log b)/l}$ and use the cube construction of \Cref{force} in dimension $b$. At each step round the one possible fractional coordinate of the hyperplane vertex to a nearest sign. Write $v$ for the rounded vector, $y$ for the running sum with the rounded steps and $\Phi(y)=\sum_j\cosh(\lambda y_j)$. Before $\|y\|_\infty$ reaches $\sqrt{l\log b}/32$, changing one coordinate by at most one gives $|\sum_j v_j\sinh(\lambda y_j)|\le b^{1/32}$. Now $v_j^2=1$ for every $j$. The exponential estimate in \Cref{force} gives, for either sign,
\[
 \Phi(y\pm v)\ge (1+\lambda^2/4)\Phi(y)-\lambda b^{1/32}
 \ge (1+\lambda^2/8)\Phi(y).
\]
Indeed $\Phi(y)\ge b$ and $\lambda b\ge b\sqrt{(\log b)/d}\ge8b^{1/32}$ for all sufficiently large $d$. Use zero steps after reaching the threshold. The growth argument of the lemma forces the threshold by the end of the block. Encode each step before giving it to the rule. The current vector still uses only earlier hidden signs, so a match forces an encoded displacement of at least one third of the original one. The block boundary argument proves the stated binary lower bound.
\end{proof}

\subsection{An Upper Bound Independent of the Dimension}\label{sec:compact}

\begin{theorem}\label{upper}
Suppose $2\le d\le m$, $\|v_i\|_\infty\le1$ and $\|v_i\|_2^2\le d$ for all $i$. Put $H=\log(6n/\delta)$ for $0<\delta\le1/4$. The online radius in the infinity norm at failure probability $\delta$ is $O\!\left(\sqrt{d+H\log^2(2d)}\right)$.
\end{theorem}

The logarithmic multiplier of $\sqrt H$ depends only on $d$, including when $H$ is much larger than $d$. At radius $O(\sqrt d)$ the theorem gives the threshold already achieved by \citet{Hmadi}. Combining this theorem with the deterministic $O(\sqrt{n\log(2d)})$ bound proved above gives $O(\sqrt{d+h\log^2(2d)})$ for all $n$ and $\delta$. For failure probabilities below $e^{-d}$, we give a refinement in \Cref{app:small} that is better for some values of $m$.

\begin{proof}
Discard entries of magnitude at most $1/n$ as they arrive. This changes every signed prefix by at most one in the infinity norm. Each resulting step has at most $dn^2$ nonzero coordinates, so at most $dn^3$ distinct coordinates will ever be used. We can initialize each coordinate at its first use. Equivalently, analyze the product law on this fixed set of coordinates, which depends only on the oblivious input. The rule need not know the set in advance.

By the stationary coupling of \Cref{sec:coupling}, it suffices to construct a positive density $f$ on the interior of a symmetric cube of half-width $O(\sqrt{d+H\log^2(2d)})$ such that, for each fixed step $v$, both translates $x\pm v$ are interior and $P=-\log f$ satisfies~\labelcref{good} except on a set of probability at most $e^{-H}$. Indeed, prior to failure the norm of every signed sum is then at most six times the half-width, and the total failure probability is at most $3ne^{-H}=\delta/2$.

Put $k=\lceil\log(2d)\rceil$ and $B=C_0\sqrt{d+k^2H}$ for a sufficiently large absolute $C_0$. In this proof, let $a=H/d$. Use $x_i=B s_i$ with independent coordinates having density proportional to $e^{-U}$ on $(-4,4)$, where
\[
 V(t)=\sum_{j=1}^k t^{2j},\qquad U(t)=V(t)+a t^{2k}.
\]
The coefficient $a$ makes the interval near the boundary sufficiently unlikely even for arbitrarily large $H$. By convexity and $U(0)=0$, $\E e^{U(s_i)/2}\le2$,
since $U(t/2)\le U(t)/2$ and one may change variables in the integral. Hence
$\Prob\{\max_i|s_i|>3\}\le2dn^3\exp(-(1+a)3^{2k}/2)\le e^{-H}/4$.
For the last inequality, $3^{2k}\ge4d^2$, $d\ge2$ and $H\ge\log(24n)$. On the complementary event both translates are interior.

For $W(t)=\min\{(1+V(t))^3,k^2(1+V(t))\}$ and $|u|\le1/(10k)$ we have
\begin{equation}\label{derivative}
 U''(t+u)\le C W(t)+C k^2 a(1+t^{2k}).
\end{equation}
Indeed on $|t|\le1/2$ the differentiated geometric series for $V''$ is bounded at $t+u$. Elsewhere every power of degree at most $2k$ grows by at most $(1+1/(5k))^{2k}$. The coefficient of $t^{2j-2}$ in $(1+V)^3$ is $j(j+1)/2$ for $1\le j\le k$, while $V''(t)\le4k^2 V(t)/t^2$ away from zero. The final monomial in $U$ contributes the second term of~\labelcref{derivative}.

Two exponential moment estimates suffice. First,
$\E[W(s_i)\exp(W(s_i)/(2k^2))]\le C$.
Indeed the absolute value of $s_i$ is stochastically dominated by its law at $a=0$, since the extra density factor is decreasing in $|s_i|$. At $a=0$ the normalizer is bounded below by integration on $[-1/2,1/2]$. The integrand including the density is at most $e^{1/2}(1+V)^3e^{-V/2}$, which is bounded. Second, $\log\E \exp(a s_i^{2k}/2)\le C\min(a,1)$.
For $a\ge1$ use $\E e^{U/2}\le2$. For $a<1$ use stochastic domination again and the concavity of $z^a$ on the positive half-line, together with $\E_{a=0} e^{s_i^{2k}/2}\le2$.

Fix a step $v$ and write $c_i=v_i^2$. Since $0\le c_i\le1$ and $\sum c_i\le d$, the two estimates and independence give, outside a set of probability at most $2e^{-2H}$,
\[
 \sum_i c_i W(s_i)\le C(d+k^2H),\qquad
 \sum_i c_i a s_i^{2k}\le C H.
\]
For the first inequality use $e^z\le1+ze^z$ at $z=c_iW/(2k^2)$, multiply the bounds and apply Markov's inequality. For the second, concavity of $z^{c_i}$ bounds the log moment at parameter $1/2$ by $C\sum c_i\min(a,1)\le C H$, and Markov's inequality applies again.

Throughout $x+t v$ for $|t|\le1$, each scaled coordinate changes by at most $1/B\le1/(10k)$. By~\labelcref{derivative} the directional second derivative of $P$ on this segment is at most $C(d+k^2H)/B^2\le1$ for sufficiently large $C_0$, using $ad=H$. Integrating against $1-|t|$ gives~\labelcref{good}. The total exceptional probability per step is below $e^{-H}$, as required.
\end{proof}

\section{Multicolor Prefix Discrepancy}\label{sec:color}

For $k\ge2$ colors, write $S_c(t)$ for the sum of the vectors assigned to color $c$ among the first $t$ arrivals, and $S(t)=\sum_{i\le t}v_i$. The usual goal is to keep every $S_c(t)$ close to $S(t)/k$. The maximum deviation and the maximum pairwise distance differ by at most a factor of two, by averaging in one direction and the triangle inequality in the other. More generally, we fix proportions $\pi_1,\ldots,\pi_k\ge0$ summing to one, and we want every $S_c(t)$ to be close to $\pi_cS(t)$.

\citet{BD} give a bound of order $m$ for equal proportions in arbitrary norms, independent of the number of colors. \citet{HPVX} study online multicolor discrepancy with Euclidean inputs and the infinity norm on the output. We give a reduction for the bounds proved here.

\begin{theorem}[Multicolor prefixes]\label{multicolor}
There is an absolute constant $C$ such that for every $k\ge2$, all proportions $\pi_1,\ldots,\pi_k\ge0$ summing to one, and all $v_1,\ldots,v_n\in B_p^m$, there is an assignment of the vectors to the $k$ colors for which
\[
 \max_{1\le t\le n}\max_{1\le c\le k}\left\|S_c(t)-\pi_c S(t)\right\|_p
\]
is at most $C$ times the upper bound of \Cref{offline}. Online, for every $0<\delta\le1/4$, there is a randomized rule that keeps it at most $C$ times the upper bound of \Cref{online} with probability at least $1-\delta$ on every fixed input.
\end{theorem}

For inputs satisfying the constraints of \Cref{sparse}, the upper bound of \Cref{sparse} carries over in the same way. The proof also gives a guarantee on each arrival. For each fixed input, the unconditional probability that a given vector receives color $c$ can be made exactly $\pi_c$. Offline, this lottery is supported on assignments satisfying the bound. Online, these probabilities are taken before conditioning on success.

Equal shares are the case $\pi_c=1/k$. For positive weights $w_c$, as considered by \citet{Weighted} for stochastic arrivals, take $\pi_c=w_c/\sum_j w_j$. The normalized pairwise difference of \citet{Weighted} equals $(w_b S_c(t)-w_c S_b(t))/(w_b+w_c)$ for colors $b,c$. The target terms cancel, so its norm is bounded by the largest individual error. For equal shares and $k=2$, the error is exactly half the signed prefix norm. Thus the online bound has the correct order in the worst case over $k$ for $n\ge m\ge2$.

\begin{proof}
We use the recursive partition method of \citet{BD}, and show how to keep its online failure probability independent of the number of colors. Use a common horizon $n$. Write $R$ for the applicable upper bound, with an absolute constant large enough that $R\ge1$.

\paragraph{Rounding a two-color split.}
To send a fraction $\alpha\in[0,1]$ of the sum to the first child, replace $\alpha$ by a random adjacent multiple of $2^{-J}$, where $J=\lceil\log_2(2n)\rceil$, preserving its expectation. Use this same approximation for the entire split. At any prefix this costs at most $n2^{-J}\le1$ in norm. Each arriving vector now has a fractional coefficient. Reduce the denominator from $2^j$ to $2^{j-1}$ for $j=J,\ldots,1$. If a numerator is odd, add a sign to it. Even numerators are unchanged. This preserves the interval $[0,1]$, and the final coefficient is zero or one.

At scale $j$ feed the vectors with odd numerators to one signing rule, replacing the other positions by zero vectors. Multiply all signs from that rule by a single independent fair sign before applying them. Conditional on the coefficients entering the scale, this preserves each coefficient in expectation. For fixed inputs the stream at a scale is a function of the initial approximation and the randomness at finer scales. It is independent of the rule and the fair sign at the current scale. Online, process each vector through all scales on arrival, using the rule's own unflipped signs in its internal state. The final coefficient selects the child immediately. The changes in the sum telescope, with the error at scale $j$ equal to $2^{-j}$ times a signed sum, up to the common sign.

Offline the prefix error is at most $1+R\sum_{j=1}^J2^{-j}\le 2R$. Online use failure probability $\delta 2^{-j}/n$ at scale $j$. This replaces $\log(2n/\delta)$ by $\log(2n^2/\delta)+j\log2\le(2+j)\log(2n/\delta)$, which increases either online upper bound by at most a factor $\sqrt{2+j}$, including its cutoff at $n$. Since $\sum_{j\ge1}2^{-j}\sqrt{2+j}<\infty$, the split has error $O(R)$ except with probability at most $\delta/n$. The other child has the opposite error. The marginal probability of the first child is exactly $\alpha$, with no conditioning on success.

\paragraph{Reducing the number of colors.}
Before any vectors arrive, set $p_i=\sum_{c\le i}\pi_c$, $p_0=0$. Draw $U$ uniformly from $[0,1)$ and put
\[
 \widehat\pi_c=\frac{\lfloor n p_c+U\rfloor-\lfloor n p_{c-1}+U\rfloor}{n}.
\]
These proportions sum to one, have the original means, and differ from the originals by at most $1/n$ each. Thus every prefix target changes by at most one. There are at most $n$ positive proportions, so we need fewer than $n$ splits.

\paragraph{Routing the vectors.}
Partition the positive proportions recursively into two groups until all groups are singletons. Ensure that every nonsingleton child has at most $2/3$ of its parent's mass. To do this, separate a color of relative mass at least $1/3$ if one exists. Otherwise accumulate colors until their relative mass first reaches $1/3$.

At each internal group, take $\alpha$ to be the fraction of its mass going to its first child. Use a fresh two-color split on the vectors routed to that group, inserting zeros elsewhere and ignoring their decisions. Conditional on the proportions and the ancestor rules, the routed input is fixed, so the split guarantees apply. A union bound gives overall failure probability at most $\delta$ online. Each color's conditional marginal given the proportions is the product of the successive fractions, hence $\widehat\pi_c$. Averaging gives $\pi_c$.

For any prefix the child's error relative to its share of the original sum equals the local split error plus the child's fraction times the parent error, using the rounded proportions. Along a path all fractions except possibly the last are at most $2/3$. The total error is at most $1+\sum_{j\ge0}(2/3)^j=4$ times the largest local error. Adding the initial target change proves the theorem.
\end{proof}

For equal shares the lower bound $\Omega(a\sqrt m)$ holds for every $k\ge2$ when $n\ge m\lfloor k/2\rfloor$. Repeat each vector of the lower bound in \Cref{offline} exactly $\lfloor k/2\rfloor$ times. For each color the discrepancy coefficient of each original vector at the endpoint is an integer minus $\lfloor k/2\rfloor/k$, of absolute value at least $1/3$. Pad with zeros as needed. The coordinate basis for $p\le2$ and orthogonality of the scaled Hadamard columns for $p\ge2$ give $\Omega(a\sqrt m)$ as before.

\subsection{Changing Shares and Color-Dependent Vectors}\label{sec:changing}

At each time $i$ let the input specify probabilities $\pi_{i,c}$ over $k$ colors, and a vector $v_{i,c}\in B_p^m$ for each color. Assign one color $c_i$ among those with positive probability. The goal is to bound the maximum over both times $t$ and colors $c$ of
\begin{equation}\label{color}
 \left\|\sum_{i\le t}\big(\mathbf1_{\{c_i=c\}}-\pi_{i,c}\big)v_{i,c}\right\|_p .
\end{equation}
Equal vectors across the colors give ordinary multicolor rounding. The general model also permits a different list of $m$ measurements for each recipient of an item.

\begin{theorem}[Online allocation]\label{allocation}
For every $k\ge2$, $n\ge m\ge2$ and $0<\delta\le1/4$, the infimum of the bounds on~\labelcref{color} that a randomized online rule can guarantee with probability at least $1-\delta$ on every fixed input has the order given in~\labelcref{optimal}, with constants independent of $k$.
\end{theorem}

The upper bound holds for all $m,n\ge1$. The rule in our proof also satisfies $\Prob\{c_i=c\}=\pi_{i,c}$ for each fixed input. In particular, it never chooses a color with probability zero.

\begin{proof}
Use the menu whose $c$th option is $e_c\otimes v_{i,c}$, where $e_c$ denotes a color coordinate vector. Each signed test fed to a dyadic scale is
\[
 w=\tfrac12(e_c\otimes v_{i,c}-e_{c'}\otimes v_{i,c'}),\qquad c\ne c'.
\]
We need a signing rule on this product space with no factor for its number of blocks.

For a fixed stream of at most $N$ tests and failure parameter $\zeta$, take the one-block law for the unit $\ell_p^m$ ball from \Crefrange{sec:walk}{sec:sharp}, with the logarithm in the length parameter replaced by $\log(12N/\zeta)$. Its support is in a ball of radius $O(a\sqrt{m+q\log(12N/\zeta)})$. For a fixed full step in the unit ball, except with probability at most $\zeta/(6N)$, both translates are interior and the potential has second difference at most $5/4$. This follows from the estimates for~\labelcref{hybrid} and the general construction of \Cref{sec:walk}. When we used a comparison of norms, take the same law rescaled back to the original space.

Take the product of $k$ copies of this law. Its support is a product of bodies and its negative log density is a sum. Only the two touched blocks require a test at $w$. Their full-step conditions both hold except with probability at most $\zeta/(3N)$. On the good event the actual half steps are interior, and convexity bounds each half-step second difference by half the corresponding full-step second difference. This gives a total at most $5/4<2\log2$. The stationary coupling applied directly to the product produces one common sign for the pair. Inactive blocks contribute zero to the difference. The failure bound is $\zeta$ with no union over all colors.

There is also a pathwise bound $O(a\sqrt{qN})$. For $p\ge2$ use the sum over all blocks of the squared $\ell_q$ norms of their current sums. For either touched block, averaging over the two signs increases its term by at most $(q-1)e^2/4$ since $\|v_{i,c}\|_q\le e$. Thus taking the better common sign bounds the potential by $O(qN)$. Every block's $p$-norm is at most the square root of the potential. For $p<2$ use squared Euclidean norms in the same argument and convert each output by the factor $a$.

\paragraph{Rounding the probabilities.} At a single arrival write $w_i$ for option $i$ and $z_i$ for its prescribed probability. Each option is supported on its own color block. We choose one option and track the difference from the prescribed average of the options. We give the argument for a general menu at a single arrival, suppressing the time index.

First suppose all probabilities are dyadic. Start at a common denominator $2^K$. To go from denominator $2^j$ to $2^{j-1}$, pair indices with odd numerators within each menu. Their number is even. For a pair $(i,l)$, change the two numerators by $+\eps,-\eps$ for a sign $\eps$. Both probabilities stay in $[0,1]$ and both numerators become even. The change in the target vector is $2^{1-j}\eps\,\frac{w_i-w_l}{2}$.
At this scale give the pairs, in menu order and any fixed within-menu order, to one signing rule. Multiply its entire output by an independent fair sign before making the changes. On a fixed input, conditional on the incoming probabilities at this scale, the expected change to each entry is zero. At denominator one this gives the asserted marginal probabilities. The accumulated errors telescope across the scales.

For online inputs fix a failure parameter $\eta$ for the whole stream. Run independent signing algorithms and independent flips at all scales. On arrival of a menu, process that menu from its finest scale to scale one and output its final index immediately. The stream of pairs at scale $j$ is determined by the input and randomness at strictly finer scales and is independent of the signing tape and flip at $j$ on a fixed input. In particular, there is no need to reveal future menus to any signing algorithm. There are at most $2^{j-1}$ pairs per menu. Use length allowance $n2^{j-1}$, padding by zeros if needed, and failure allowance $\eta 2^{-j}$. Conditional application at each scale and a union bound give total failure at most $\eta$. After scaling by $2^{1-j}$, the sum of the radii is at most
\[
 C a\sum_{j\ge1}2^{1-j}\sqrt{m+q(\log(2n/\eta)+2j\log 2)}
 \le C' a\sqrt{m+q\log(2n/\eta)} .
\]

To use a deterministic cutoff, the signing rule at scale $j$ can instead have its pathwise bound proportional to $\sqrt{n2^{j-1}}$, with the geometric sum still finite. Flipping its outputs is external to the signing rule. Its internal history always uses its own unflipped outputs. Thus the cutoff holds on every input and tape.

For arbitrary real probabilities, let $s$ be the number of options. First replace the entries upon arrival by random multiples of $2^{-K}$ with their original expectations and with individual errors at most $2^{-K}$, keeping the sum one. The denominator can depend just on the current menu size and $n$. For example take $2^K\ge 4ns$. To construct the replacement, take floors of the scaled entries, and round the remaining fractional parts to zero or one with the same means and sum. Whenever two fractional parts are present, move in the direction $(1,-1)$ to one of the two endpoints of the feasible segment, with probabilities preserving the means. Each round eliminates at least one fractional part, and a single fractional part is impossible by integrality of the sum. The error in the original target at this menu is at most $2s\,2^{-K}$ after subtracting any one option from all options. This costs at most one over the stream.  Conditional on all these independent preliminary choices for a fixed stream, the preceding online proof applies. This proves the exact unconditional marginals.

Apply this construction to the $k$ options at each arrival with $\eta=\delta$. An option of probability zero is never selected. For the lower bound, give two colors equal shares and identical input vectors at every step, giving the other colors share zero. The first block of the error is exactly half a signed prefix, so the lower bound follows from \Cref{online}.
\end{proof}

The same argument gives the allocation version of \Cref{sparse} when every $v_{i,c}$ obeys both input constraints. For the pathwise cutoff use the potential $\sum_c G(y_c)$ from that proof, where $y_c$ is the current sum in block $c$. The recurrence holds with $d$ unchanged because a pair of half steps has combined squared Euclidean norm at most $d/2$. The lower bound again uses just two available colors.

\section{Prefix Discrepancy on Rooted Trees}\label{sec:trees}

\citet{BJMSS22} study prefix discrepancy on rooted trees and more general graphs. \citet{KRR} use an edge formulation with Euclidean inputs, which we follow. Here the tree and all edge vectors are given in advance. A single sign on each edge must work on every path containing it. A tree with one leaf is exactly the original signing problem.

\begin{theorem}[Dependence on the leaves]\label{treeintro}
Let a finite rooted tree have $L$ leaves and vectors $v_e\in B_p^m$ on its edges. One can choose signs $\eps_e\in\{-1,1\}$ so that for every vertex $u$, the path $P_u$ from the root to $u$ satisfies
\begin{equation}\label{leaves}
 \left\|\sum_{e\in P_u}\eps_e v_e\right\|_p
 \le C a\sqrt{q\big(m\log(2m)+\log L\big)}
\end{equation}
for an absolute constant $C$. For $m\ge2$, the worst case over trees with $L$ leaves requires $\Omega(a\sqrt{m+q\log L})$.
\end{theorem}

In the cube the upper bound is $O(\sqrt{m\log^2(2m)+\log(2m)\log L})$. For $m\ge2$ and every $p$, the two bounds match when $\log L\ge m\log(2m)$. If the depth is at most $n$, we also obtain the upper bound $O(a\sqrt{m+q\min\{n,\log(2nL)\}})$ from \Cref{online}, as shown at the end of the proof of the upper bound. Subtracting two root sums also bounds every downward subpath at twice the radius.

\begin{proof}
Set $T=C_1(m\log(2m)+\log L)$ with $C_1$ large enough for \Cref{path} and $2L e^{-T/2}<1$. Use the lemma with $r=q$, since $\|v_e\|_q\le e$ for all $p$. The law $\mu$ and the ball $S$ are common to all paths.

Suppress each nonroot vertex with one child and retain the ordered list of original steps on each resulting edge. There are at most $2L-1$ resulting edges since there are at most $L-1$ branching vertices. Define continuation costs backwards on this smaller tree. At a leaf set the cost to zero. At an internal vertex $u$ put
\[
 f_u(x)=\max_{w\text{ child of }u} W^{uw}_{f_w}(x),
\]
where the superscript specifies the list stored on edge $uw$. All these functions are nonnegative, convex and Euclidean $1$-Lipschitz by \Cref{sec:path}. The recursion allows the opponent to select the outgoing edge before the player starts its list, and it tests every intermediate state on that list.

Bound the maximum by the sum and use~\labelcref{chain} once per resulting edge. The integral of the root cost is at most $(2L-1)e^{-T/2}<1$. Hence some $x\in S$ admits a strategy keeping every state on every path in $S+3\B$. Apply the extraction in \Cref{sec:extract} on the original edges. At a branch pass the same incoming distribution to each outgoing edge separately. This fixes one sign per edge while preserving every earlier mean on its root path. Each signed root sum therefore has $q$-norm at most $2B+3$. Using $\|y\|_p\le a\|y\|_q$ proves~\labelcref{leaves}.

For depth at most $n$, run \Cref{online} with failure parameter $1/(4L)$ on each root-to-leaf path, padding with zeros and using the same random tape. Decisions agree on shared prefixes, and a union bound gives a tape on which every path succeeds.

For the lower bound use the example of \Cref{offline} on a single path. For the other term let $l=\lfloor\log_2 L\rfloor$ when $L\ge2$. Encode the rule of \Cref{force} in a tree, starting with one edge and following each nonfinal edge by two continuations indexed by the sign chosen on it. Every signing realizes a path following the rule. This uses $2^{l-1}\le L$ leaves. Add zero branches to either example if necessary. As in \Cref{sec:lower}, the dimension term covers $l<q$ when $p\ge2$ and $l<m$ when $p\le2$. The larger lower bound gives the claim.
\end{proof}

\paragraph{Fixed color shares.} The multicolor proof also applies to these trees. Take the maximum depth as the horizon in both preliminary approximations and perform each offline signing on the entire tree, using zeros on the edges that do not reach the current split. The pathwise estimates then hold simultaneously for all vertices, with no change in the number of leaves.

\section{A Random Walk Bound in Arbitrary Norms}\label{sec:general}

We return to the setting of \Cref{sec:walk}. Thus $X$ is a finite-dimensional normed space with unit ball $K$, the set of allowed steps is $\mathcal V\subseteq K$, and $A_H$ is the supremum of the expected norm of a walk of $H$ steps from $\mathcal V$ with independent fair signs, where each step may depend on the preceding signs.

\begin{theorem}\label{general}
Let $r\ge1$ be the dimension of the span of $\mathcal V$. For every finite rooted tree with $L$ leaves and vectors in $\mathcal V$ on its edges, there is a signing for which every root-path sum has norm at most $C A_{H_0}$ in $X$, where $H_0=\lceil r\log(2r)+\log(2L)\rceil$ and $C$ is an absolute constant.
\end{theorem}

For instance, if $X$ is the cube norm restricted to an $r$-dimensional subspace of $\R^m$, and all steps satisfy the two constraints of \Cref{sparse}, the bound is $O(\sqrt{(r\log(2r)+\log(2L))\log(2d)})$. Taking $d=m$ removes the Euclidean constraint. If instead the ambient norm is $\ell_p^m$, \Cref{sec:walk} gives \Cref{treeintro} by taking $r=m$. \Cref{general} applies to any norm, with no assertion of tightness in general.

In the proof, we restrict the output norm to the span of the steps. We may suppose that $\mathcal V$ is compact and symmetric, spans our space, contains zero and contains a unit vector. Indeed we can add opposite directions and zero, take the closure, and normalize by the largest allowed norm. Opposite directions can be absorbed into the fresh fair sign, and a zero step can be simulated by averaging a pair of opposite directions as in \Cref{sec:walk}. The result is trivial if all directions are zero. The online counterpart, proved in \Cref{sec:walk}, uses $H=\lceil r+\log(6n/\delta)\rceil$ in place of $H_0$.

\subsection{An Integral Comparison on Paths}

Use John's ellipsoid~\citep{John} to put the output unit ball in the position $\B\subseteq K\subseteq\sqrt r\,\B$. Use the game value $W_f$ of \Cref{sec:path} with the center restricted to $[-A,A]$ for the value of $A$ below. Convexity and the Lipschitz property hold by the same argument.

Let $M$ denote the size parameter called $m$ in \Cref{app:start}. Suppose $\mu$ satisfies the hypotheses of \Cref{game} at index zero in dimension $r\le M$, with $M\log M\le T\le M^2/10$ and exceptional probability at most $e^{-T}$. Write $S=\supp\mu$, $A=3/2+r/(4M)$ and $e=2M^{C(r+1)}e^{-T}$ with $C$ as in \Cref{game}. If $e<1/2$ then for every word of tested steps
\begin{equation}\label{genchain}
 \mu W_f\le\mu f+ (3+\diam_2 S)e.
\end{equation}
Indeed outside a set of measure at most $e$, \Cref{game} with zero charges gives strategies inside $S+2\B$ whose optimal centered integral is at most $e$. On this set of retained starts, $W_f$ is bounded by that optimal constrained cost since $f\ge0$. At some retained point $W_f\le\mu f+2e$, so everywhere on $S$ we have $W_f-\mu f\le 2e+\diam_2 S$. This pays for the excluded starts. In particular~\labelcref{genchain} has no factor depending on the length of the word or on the size of an additive constant in $f$.

\subsection{Building One Distribution for All Paths}

Choose $T=\lceil D_0 H_0\rceil$ and $M=r+\lceil4\sqrt T\rceil$, where $D_0$ is a sufficiently large absolute constant. These choices give
\begin{equation}\label{treepar}
 M\log M\le T\le M^2/10,\qquad
 2L(3+M^3)\,2M^{C(r+1)}e^{-T}<1/2 .
\end{equation}
For the first lower inequality use $M\log M=O(r\log(2r)+\sqrt T\log(2T))$. For the second bound use $M\le 7T$, $(r+1)\log T\le 2r\log r+2r\log(2D_0)+2H_0$ by $\log(H_0/r)\le H_0/r$. Thus the logarithms of the factors preceding $e^{-T}$ are $O_C((1+\log(2D_0))H_0)$. We may increase $D_0$ to meet the lower size threshold in the appendix and all absolute size requirements below.

Use \Cref{bell} with $H=T$ and put $D_1=10^{12}$. Let $\rho_0$ be a centered smooth probability density supported on $\B$, constructed by taking independent coordinates with the same fixed even smooth bump density on $[-1,1]$ scaled by $1/\sqrt r$. Put $G=F*\rho_0$. Thus $\|x\|_X\le G(x)\le\|x\|_X+A_T+1$ by Jensen and the triangle inequality. For the directional curvature we need a bound at infinitesimal scales. We convert the unit-step inequality of \Cref{bell} to such a bound by one Gaussian convolution with a carefully chosen covariance.

Assume the compact step set spans the space, restricting the space first if necessary. Choose $w_1,\ldots,w_T\in\mathcal V$ to maximize the determinant of $J=\sum_i w_iw_i^\top$. Then $J$ is positive definite and for every $v\in\mathcal V$, $v^\top J^{-1}v\le r/(T-r)$.
Indeed choose $i$ with $w_i^\top J^{-1}w_i\le r/T$ by the trace identity. The determinant after replacing $w_i$ by $v$, divided by $\det J$, is
\[
 (1-w_i^\top J^{-1}w_i)(1+v^\top J^{-1}v)+(w_i^\top J^{-1}v)^2\le1
\]
by the matrix determinant lemma and maximality.

Let $Z$ be centered Gaussian of covariance $\Sigma=rJ/(T-r)$. Thus $\Sigma\succeq vv^\top$ by Cauchy--Schwarz in the $J$ metric. For independent standard normals $g_i$,
\[
 \E\|Z\|_X=\sqrt{\frac r{T-r}}\ \E\Big\|\sum_i g_i w_i\Big\|_X
 \le\sqrt{\frac r{T-r}}\ \E\max_{i\le T}|g_i|\ A_T\le C_2 A_T.
\]
Indeed, conditional on the magnitudes, divide by the largest magnitude and use the convex hull observation of \Cref{sec:walk}. The Gaussian maximum has expectation at most $\sqrt{2\log(2T)}$ by its exponential moments. The last bound uses $T\ge D_0 r\log(2r)$, since $\log(2T)/(T-r)$ decreases for $T>r\ge1$ with $T\ge2$.

Write $\widetilde G(x)=\E G(x+Z)$. Then
\[
 \|x\|_X\le\widetilde G(x)\le \|x\|_X+C_3 A_T,\qquad
 0\le v^\top\nabla^2\widetilde G(x)v\le 16 A_T/T\quad(v\in\mathcal V).
\]
The first estimates follow by Jensen and Lipschitz continuity. For the second, write $Z$ in distribution as $Z'+g v$ with $Z'$ an independent Gaussian of covariance $\Sigma-vv^\top$ and $g$ standard normal. For $f(t)=G(x+Z'+tv)$ we have $\int_{-1}^1(1-|u|) f''(j+u)\,du\le 2A_T/T$
at each integer $j$ by \Cref{bell} and convolution. By convexity the integral of $f''$ on $[j-1/2,j+1/2]$ is at most $4A_T/T$. The sum over $j$ of the maxima of the standard normal density on these intervals is at most four, by monotonicity on the two half-lines. This proves the directional estimate. All differentiations are justified since $G$ is obtained by convolution of a Lipschitz function with a smooth compactly supported density. In particular $\|\nabla G\|_2\le1$ and the Euclidean operator norm of its Hessian is at most $C r^2$, by transferring one derivative to the bump whose coordinate derivatives have $L^1$ norms $O(\sqrt r)$. The same bounds hold after Gaussian averaging.

Take density proportional to $\exp(-P)$ on $S=B K$, with
\[
 P=\frac{T\widetilde G}{D_1 A_T},\qquad B=100(D_1+C_3)A_T .
\]
It is log-concave and smooth in the interior. When $B/2\le\|x\|_X\le B$, we have $P(x)-P(x/2)\ge4T$ by the two bounds on $\widetilde G$. Hence the outer half has mass at most $2^r e^{-4T}\le e^{-T}$. From every point in the inner half, the segments and neighborhoods tested in the appendix stay in the interior since $\|v\|_X\le1$ and $\|\cdot\|_X\le|\cdot|_2$. For clarity, if the fixed one-dimensional bump is $\psi$, each partial derivative of $\rho_0$ has $L^1$ norm $\sqrt r\,\|\psi'\|_1$. Differentiating the convolution once on each factor and using the Euclidean Lipschitz bound of $F$ yields $\|\nabla^2 G\|_{\mathrm{op}}\le r\|\psi'\|_1$. Gaussian convolution preserves this bound. The directional curvature is at most $16/D_1$, and the gradient and Euclidean Hessian bounds sum to at most $M^{20}$ by $T\le M^2/10$ and $A_T\ge1$. The step lengths are at most $\sqrt r$, and $\diam_2 S\le 2B\sqrt r\le M^3$ for large $D_0$ since $A_T\le T$. This verifies the hypotheses of~\labelcref{genchain}.

\subsection{Paying Once for Each Unbranched Path}

Suppress all nonroot vertices with one child, storing the entire word on each resulting edge. There are at most $2L-1$ resulting edges, since there are at most $L-1$ branching vertices. At a leaf put the continuation value equal to zero. At any other vertex take the maximum, over its outgoing edges, of $W_f$, where $f$ is the continuation value at the far endpoint of that edge. These are all nonnegative, convex, Euclidean $1$-Lipschitz functions. This recursion allows the opponent to choose the outgoing edge before the player starts that edge's word. Intermediate states within the word are included in the cost.

Use~\labelcref{genchain} for each edge and bound each maximum by a sum. The mean root value is at most $2L(3+\diam_2 S)e<1$ by~\labelcref{treepar}. Some $x\in S$ therefore admits a strategy with every state in $S+3\B$, on every path.

It remains to extract one sign per original edge. At the root put unit mass on the empty history. At a vertex pass the same incoming distribution to each outgoing edge separately. If the mean center for an edge under this distribution is $\alpha$, splitting the mass at each history between the two opponent decisions can achieve every mean coefficient in $[\alpha-1,\alpha+1]$. This interval contains a sign since $|\alpha|\le A\le2$. Choose that sign for the edge and propagate the resulting distribution to its child. Earlier means on the path are unchanged. At each vertex the signed sum is the mean state minus $x$, so its norm is at most $2B+3$. Since $A_T\le\lceil T/H_0\rceil A_{H_0}$ by subadditivity, this proves \Cref{general}. The only possible dependence on the depths in this argument was eliminated by~\labelcref{genchain}.

\section{Discrepancy of Permutations}\label{sec:perm}

For a list of $k$ permutations of $[n]$, a test is a nonempty prefix in a specified permutation, or, in the interval version, a nonempty interval in a specified permutation. For a coloring $\chi\in\{-1,1\}^n$ the discrepancy of a test $A$ is $|\chi(A)|=|\sum_{i\in A}\chi_i|$. Set $u=\min\{k,n\}$ and $B=\sqrt{u\log(2n/u)}$.

\begin{theorem}\label{thm}
There are absolute constants $c,c'>0$ with the following properties for all $k\ge3$ and $n\ge1$. There is a list of $k$ permutations of $[n]$ for which every coloring has discrepancy at least $cB$ on a fraction at least $c$ of the prefixes and on a fraction at least $c$ of the intervals. Conversely, for any list of $k$ permutations of $[n]$, there is a distribution on colorings with $\Prob\{|\chi(A)|\ge tB\}\le 2e^{-c' t^2}$ for every individual test $A$ and every $t\ge0$.
\end{theorem}

The lower bound also holds when identical tests are counted only once. For a family $\mathcal A$ of tests, define its $p$-mean under $\chi$ to be $(|\mathcal A|^{-1}\sum_{A\in\mathcal A}|\chi(A)|^p)^{1/p}$.

\begin{corollary}[Power means]\label{pmean}
For every fixed $1\le p<\infty$ and all $k\ge3$ and $n\ge1$, the largest possible value over lists of $k$ permutations of $[n]$ of the minimum $p$-mean over colorings is $\Theta_p(B)$, both for prefixes and for intervals.
\end{corollary}
\begin{proof}
The lower bound is immediate from the first part of \Cref{thm}. For the upper bound, integrating the tail in \Cref{thm} gives $\E|\chi(A)|^p\le C_pB^p$ for every test $A$. Averaging over the tests and choosing a coloring of at most the mean cost proves the claim.
\end{proof}

In particular, this gives the joint order of the mean absolute and root-mean-square discrepancies. For $k=1,2$ the order is one, by pairing consecutive positions in the two orders and alternating along the resulting paths and even cycles. A constant fraction of the tests in any one order have odd size.

\citet{F} proved a root-mean-square lower bound of order $\sqrt{\log n}$ for six permutations. The upper bound in \Cref{thm} follows directly from \citet{SST}.

\citet{BN} ask for the order of the maximum discrepancy, and note that $O(\sqrt k+\log n)$ would be consistent with the known results. \Cref{thm} rules out this possibility, even for the mean absolute discrepancy. For example, take $k$ tending to infinity and $n=\lceil k\exp(\sqrt k)\rceil$. The lower bound is of order $k^{3/4}$. Writing $D(k,n)$ for the worst-case optimum of the maximum, for $3\le k\le n$ we still have the bounds
\[
 \log(2n)+\sqrt{k\log(2n/k)}\ \lesssim\ D(k,n)\ \lesssim\ \sqrt k\log(2n/k),
\]
using the three-permutation lower bound~\citep{NN} and the partial and full colorings of \citet{SST}.

\subsection{The Lower Bound}

We first choose a list of sign vectors that tests every possible coloring of a block of elements. The two moments below will allow us to show that many tests have large discrepancy.

\begin{lemma}\label{rows}
For every positive integer $r$ there is a list of $N=1024r$ vectors $h\in\{-1,1\}^r$ such that, for a uniform list entry and every $x\in\{-1,1\}^r$,
\[
 \E_h |\langle h,x\rangle|\ge c_0\sqrt r,\qquad
 \E_h\langle h,x\rangle^2\le 8r
\]
for an absolute $c_0>0$.
\end{lemma}

\begin{proof}
Take independent uniform vectors. For one such row and a fixed $x$, the variable $Z=\langle h,x\rangle/\sqrt r$ has second moment one and fourth moment $3-2/r$. Paley--Zygmund gives $\Prob\{|Z|\ge1/\sqrt2\}\ge 1/12$. By the multiplicative Chernoff bound the probability that fewer than $N/24$ rows satisfy this inequality is at most $e^{-N/96}$. Also $\E e^{tZ}\le e^{t^2/2}$ by $\cosh s\le e^{s^2/2}$. With an independent standard Gaussian $G$,
$\E e^{Z^2/4}=\E e^{GZ/\sqrt2}\le \E e^{G^2/4}=\sqrt2$.
Thus the probability that the average of $Z^2$ exceeds eight is at most $(\sqrt2 e^{-2})^N$. A union bound over $2^r$ choices proves the lemma with $c_0=1/(24\sqrt2)$.
\end{proof}

\paragraph{The elements and the orders.}
Assume $n\ge3$. If $u\ge8192$, take $r=\lfloor u/4096\rfloor$ and the list of \Cref{rows}. Otherwise take $r=1$ and the single row $h=(1)$, which satisfies the same estimates. Let $d$ be the largest integer with $r(2^{d+1}-1)\le n$. Then $d\ge1$, $r\asymp u$, $d\asymp\log(2n/u)$ and $r2^d>n/4$. Take a complete binary tree of depth $d$ with $r$ distinct elements at each node, including the leaves. Append the unused elements in the same order at the end of every permutation.

Each row $h$ produces four permutations. Within a subtree visit its left child before its right child. The elements of the root of that subtree can be placed before both children, between them, or after both. For the $j$th element, use the following placement in every internal node. Break ties by $j$.
\[
\begin{array}{c|cccc}
 &1&2&3&4\\\hline
 h_j=1 &\text{before}&\text{between}&\text{after}&\text{between}\\
 h_j=-1&\text{between}&\text{before}&\text{between}&\text{after}
\end{array}
\]
Within each leaf use the same cyclic shift of its $r$ elements in the four orders, with the shift given by the row's list index modulo $r$. When $r=1$, orders two and four coincide so we keep three, with coefficients $1,-2,1$. Otherwise there are $4N\le k$ orders. Repeat the list as evenly as possible to reach $k$. Repetition loses at most a factor two in a lower bound on the proportion of tests.

\paragraph{Recovering a martingale.}
Fix any coloring. Write $x_w\in\{-1,1\}^r$ for the colors at internal node $w$. Choose a row $h$ uniformly and a leaf uniformly and independently. At step $i$ of the path write $w_i$ for the parent, and $\sigma_i=1$ for a left turn and $-1$ for a right turn. Define
\[
 S=\sum_{i=1}^d\sigma_i\langle h,x_{w_i}\rangle,\qquad
 T=\sum_{i=1}^d\sigma_i\operatorname{sgn}\langle h,x_{w_i}\rangle,
 \qquad \operatorname{sgn}(0)=1.
\]
Let $P_j$ be the prefix sum through the same position in this leaf in permutation $j$ of the row. Then $P_1-P_2+P_3-P_4=S$. All off-path subtrees are either wholly included or wholly excluded in every order. The partial leaf cancels. At an ancestor a positive entry of $h$ contributes its color on a left turn and the negative of its color on a right turn. A negative entry reverses these signs.

Conditionally on $h$, the turns are independent fair signs. In particular $S$ and $T$ have conditional mean zero, and the increments of $T$ are themselves independent fair signs, since the multiplier of $\sigma_i$ is determined by earlier turns. Cross terms at unequal times vanish by conditioning before the later turn. The node $w_i$ is independent of $h$, so \Cref{rows} gives
\[
 \E ST\ge c_0d\sqrt r,\qquad \E S^2\le8rd,\qquad \E T^4=3d^2-2d.
\]

For the interval assertion take two independent uniform leaves with the same row and write $S',T'$ for the second path. The differences of the two prefix sums are signed interval sums with a common orientation because the leaves occur in the same order. For either $(U,V)=(S,T)$ or $(S-S',T-T')$, conditional centering and conditional independence of the paths give $\E UV\ge c_0d\sqrt r$, $\E U^2\le16rd$ and $\E V^4\le48d^2$, the last also following from $(a-b)^4\le8(a^4+b^4)$.

Let $E=\{|U|\ge a\sqrt{rd}\}$. Apply Cauchy--Schwarz on $E$ and bound $\E[V^2\mathbf1_E]$ by H\"older. We obtain
\[
 c_0d\sqrt r\le\E UV\le a\sqrt{rd}\,\E|V|+
 (\E U^2)^{1/2}(\E V^4)^{1/4}\Prob(E)^{1/4}.
\]
Since $\E|V|\le48^{1/4}\sqrt d$, choosing $a=c_0/(2\cdot48^{1/4})$ gives $\Prob(E)\ge c_1>0$ for an absolute $c_1$. On this event at least one of the orders has a test of discrepancy at least $a\sqrt{rd}/4$.

\paragraph{Counting the tests.}
For $r\ge2$ allow all cuts strictly inside each leaf, and for $r=1$ use the cut just after its only element. There are at least $r2^d/2>n/8$ cuts. Within a row these choices label distinct prefix positions in each permutation. For the interval argument, on $E$ the two leaves are distinct, since identical leaves give $U=0$. Each unordered pair of cuts gives a different interval in its permutation, and reversing the two cuts costs a factor of at most two. The event depends only on the leaves and the row. This proves the claimed proportions because the number of possible tests in one permutation is $n$ or $n(n+1)/2$.

For the assertion about distinct tests, a prefix cut strictly inside a leaf specifies a nonempty proper cyclic initial segment of its elements. This identifies the shift. For intervals between distinct leaves, the partial final leaf likewise identifies the shift. Each shift occurs in only $1024$ rows before repetitions, so every counted set has bounded multiplicity in the original list. For $r=1$ this follows from the constant list size. Repeating permutations does not change the collection of distinct tests. For $n<3$ use any one order repeated and the odd-size tests.

\subsection{The Upper Bound}

For $k<n$, while more than $k$ elements remain, apply the partial coloring theorem of \citet{SST} to the induced permutations to color at least half of them with discrepancy $O(\sqrt k)$. Fix these partial colorings on disjoint supports. Multiply each of them by its own independent fair sign. Color the at most $k$ leftover elements independently with fair signs. For every fixed test the resulting sum is a sum of independent fair signs times constants, since the restriction of an interval remains an interval or is empty. The sum of squared constants is $O(k\log(2n/k))$. If $k\ge n$ just take independent fair signs on all elements. The exponential moment estimate for fair signs gives the stated tail in both cases.

\section{Open Questions}\label{sec:open}

\Cref{cube} leaves a logarithmic gap for sequences of arbitrary length. By \Cref{cubeonline}, the gap can only matter when $\log(2n)$ is larger than order $m/\log(2m)$.

\Needspace{4\baselineskip}
\begin{open}[\citet{Spe86,BJMSS22,BN}]
Does every sequence of vectors in $[-1,1]^m$ have a signing for which all signed prefix sums have infinity norm $O(\sqrt m)$?
\end{open}

The dimension and the length of the sequences in \Cref{main} grow with $d$. For $d=2$, a constant bound is known~\citep{LR,Wang}.

\Needspace{4\baselineskip}
\begin{open}
Is there a function $f$ such that every sequence of vectors in $[-1,1]^m$ with at most $d$ nonzero entries each has prefix discrepancy at most $f(d)$, independently of $m$ and $n$?
\end{open}

\Cref{sparse} determines the sparsity needed for an online bound of $O(\sqrt d)$ only when $m$ is not too large compared to $d$.

\Needspace{4\baselineskip}
\begin{open}
For every $m$ and at constant failure probability, does $d=\Omega(\log n\log\log n)$ suffice for an online bound of $O(\sqrt d)$ on $n$ vectors in $[-1,1]^m$ with at most $d$ nonzero entries each?
\end{open}

\Cref{pmean} determines the order of every fixed finite power mean for $k$ permutations, but not the order of the maximum.

\Needspace{4\baselineskip}
\begin{open}[\citet{BN}]
What is the largest possible discrepancy of the set system of all prefixes of $k$ permutations of $[n]$, up to constant factors?
\end{open}

\begingroup
\small
\raggedright
\setlength{\emergencystretch}{3em}
\bibliography{prefix-discrepancy}
\endgroup

\clearpage
\appendix
\section*{\centering Appendix}

\section{The Game and Quantitative Conventions}\label{app:start}

The following four appendices prove the game estimate used in \Cref{path}. Here $m$ denotes the size parameter $M$ of \Cref{sec:path}. The initial dimension $d$ is the dimension of the input space in that section. The estimate uses a game form of the signed section operation in the proof of \citet{Eucl}. The center bound, the tube radius and the regularity conditions below leave room for changes of variables as the dimension decreases. The proof first compares a block of steps to a problem of smaller dimension. It then combines blocks by a backward recursion whose errors sum independently of the number of blocks.

Throughout, $m$ is sufficiently large, $d\le m$ is the current dimension, $|\cdot|$ is Euclidean norm and $\B$ is the closed Euclidean unit ball in the current space. All supports are closed. Write $\mu f=\int f\,d\mu$. A word acts by $X_j=X_{j-1}+c_jv_j$. At the node before step $j$ the player chooses $a_j$ and then the opponent chooses $s_j\in\{-1,1\}$, giving $c_j=a_j+s_j$. A strategy can depend on the initial position and on all earlier choices. Its cost is the maximum payoff over paths. The starting law $\mu$ has compact convex support $S$ of affine dimension $d$ and mean $o$. We work in its affine hull with all steps parallel to that space. Use center bound $A_d=3/2+d/(4m)$ and require every state, including the last, to lie in $S+R_d\B$ with $R_d=1+d/m$. We allow the payoff
\begin{equation}\label{pay}
 f(X_n)+\sum_{j=1}^n \big[b_jc_j+u_j\cdot(X_{j-1}-o)\big],\qquad
 s=\sum_j(|b_j|+|u_j|),
\end{equation}
where $f$ is globally convex and Lipschitz. We call the summands charges. The optimal value is an extended real function, with value $+\infty$ at infeasible starts. All games have finite trees. Minima under closed constraints exist by compactness when feasible. The sublevel sets are closed by the same argument. Without the state constraints, values obtained with continuous convex stopping penalties are finite convex functions, by interpolation of two strategies with common opponent decisions. They are Lipschitz with bound the largest terminal or stopping Lipschitz bound plus $\sum_j|u_j|$, by using unchanged centers. We also use these observations for empty words.

\paragraph{Uniformity.} A polynomial factor will mean at most $m^C$ for a fixed constant $C$, with no dependence on the word length, even in a subproblem. An inverse polynomial means $m^{-C}$ for a fixed positive $C$. We use $\mathcal P$ for polynomial factors, which can differ by occurrence. When choosing an inverse polynomial sufficiently small compared with previously fixed polynomial quantities, we take its exponent larger than the finitely many exponents required. We specify the order of these choices below. In particular we do not allow this exponent to change with the dimension in the induction. The notation $a\ll b$ for choices of positive parameters means we can make $a/b$ tend to zero at least as fast as a specified inverse polynomial.

Allow any $m\log m\le T\le m^2/10$ and put $e_*=e^{-T}$. All polynomial bounds and all exponents below are uniform over this range. We impose the following regularity conditions on the distributions used in the induction. A law at integer index $0\le j\le 6m$ has a log-concave density on its affine space, smooth and positive in the interior of $S$. Its diameter is at most $m^3+jm$ and step lengths at most $m^2+j$. Outside a set of probability $\xi$, a point $x$ has the following properties for each step $v$, also including the zero vector. On the region
\[
 x+t v+z,\qquad |t|\le 300-j/(10m),\quad |z|\le(10m-j)m^{-50},
\]
the negative log density $P$ is finite and smooth, $|\nabla P|+\|\nabla^2 P\|_{\rm op}\le (j+1)m^{20}$, and $v^\top\nabla^2P\,v\le(1+j/(10m))10^{-9}$. The exceptional set can be enlarged. All these conditions are relative to the affine space. They imply that shifting a good point by at most $m^{-51}$ changes the density by a factor at most two. Only steps of the word under consideration have to be tested.

\begin{lemma}[Game estimate]\label{game}
For suitable absolute constants $C,C_0$ put $e_d=m^{C(d+1)}(\xi+e_*)$ and $\lambda=m^{-C_0}$. At any index $j\le 6(m-d)$ we may exclude a set of starting points of measure at most $e_d$. On the remaining starts the game is feasible and the integral of the optimal cost minus $\mu f$ is at most $\lambda s+e_d(\lip f+s)$.
\end{lemma}
The integral here is unnormalized and the constant $\mu f$ is subtracted inside it. We prove the lemma by induction on $d$. \Cref{sec:block,repeat} give the induction step. We need the general charges because projecting a block into a hyperplane produces a linear cost on the projected path, even when the original game has no charges. Dimension zero follows by taking $a_j$ opposite $b_j$ with magnitude one, and empty words are immediate. When $e_d\ge 1$ the conclusion is vacuous. In proving the induction step we write $e=m^{Cd}(\xi+e_*)$. Factors $\mathcal P e$ include integrated lower-dimensional exceptions. All exponents in $\mathcal P$ are fixed before $C$ is chosen. Thus we may suppose $\mathcal P e$ smaller than any of the finitely many required inverse polynomials whenever $e_d<1$.

\subsection{Changes of Law}

We list the changes used on a descent. All are performed conditionally when appropriate.
\begin{enumerate}
\item We may contract the law toward any point of $S$ by a fraction at most $m^{-100}$, keeping the word unchanged. This means applying $x\mapsto(1-\theta)x+\theta x_0$. It uses one index. In the old coordinates the tested direction and the perturbation radius are divided by $1-\theta$, which fits the preceding slack. Restriction to parallel affine slices with their conditional densities and steps parallel to the slices is also allowed.
\item We may condition on the coordinate along a unit vector $w$ and project the word off $w$ if $|w\cdot v|\le m^{-100}$ for every step. The slice density differs from the old one by a normalizing factor. The projected tested segment is within $300m^{-100}$ of the old one and the change in the Hessian quadratic form is bounded by $(2|v|+1)(j+1)m^{20}m^{-100}$. This uses one index.
\item On a set of orthonormal axes reveal $Y_i=x_i+\tau_i N_i$ with independent noises of density proportional to $\exp(-(1-t^2)^{-20})$ on $(-1,1)$, where $0<\tau_i\le1$. Use coordinates $(x_i-Y_i)/\tau_i$ on these axes, transforming the steps accordingly. Assume $|v_i|/\tau_i\le m^{-100}$ there. This uses one index. The old part of the potential pulls back by a map of norm at most one. The new part is a sum of bump potentials in the new coordinates. Except with probability at most $e_*$, all noise coordinates have distance at least $m^{-1}$ from the endpoints, and in fact at least $m^{-1/5}$ for large $m$, by direct integration. On the slightly enlarged tested segments the gradient and Hessian norms contributed by this sum are less than $m^{10}$, and its directional Hessian is at most $m^{11}m^{-200}$. Diameter increases by at most $2\sqrt m$ and step lengths by at most one. The inverse coordinate map on displacements has norm at most one.
\end{enumerate}
In each disintegration one uses the conditional probability of failing the previous good-point requirements, including the noise requirement if applicable. Its integral is at most $\xi+O(e_*)$ over a bounded number of changes. In particular, even if a conditional law has no useful bound, the total measure of starts discarded by \Cref{game} in lower dimension is at most $O(e)$ by integration.
\paragraph{Measurability.} The conditional supports have nonempty relative interior almost surely. Use coordinates on the slice and test the strict support inequalities on a countable dense list of points. The resulting list is dense in the support and remains so under the invertible affine rescalings and contractions. Infima of continuous costs depending measurably on the conditioning data are measurable by taking infima over this list. For a convex cost one can choose a measurable minimizer by first adding $|x|^2/k$ to the cost. For fixed $k$ the unique minimizer is the limit of the first list members within $1/l$ of the infimum as $l\to\infty$, by compactness. As $k\to\infty$ the minimizers converge to the minimum-norm minimizer of the original cost, again by compactness and uniqueness. All linear extensions and lifts needed for estimates of costs can be fixed for a given word and linear functional. When a lift depends on the starting point we need only its pointwise existence.

We only integrate values and pointwise bounds on them. We may use infeasibility as the canonical exclusion event for a child game. Indeed, reinstating the discarded feasible points increases the centered integral by at most $\mathcal P(\lip f+s)$ times the discarded probability, by the tube bound. This polynomial factor is included in the passage from the child error to the parent error. Distances to conditional supports are measurable by the same dense lists and are continuous in the state variable. For a tree with parameters, minimize over rational center assignments with the tube enlarged by $1/k$, and take the limit as $k$ increases. Compactness and continuity in the assignments give the constrained value, including infinity, as a Borel function.

\section{Two Elementary Comparisons}\label{app:elementary}

\paragraph{One step.} For a convex $L$-Lipschitz $F$ define $U(x)$ by minimizing $\max_{s=\pm1} [F(x+(a+s)v)+b(a+s)]$ over $|a|\le3/2$. Then
\begin{equation}\label{single}
 \mu U\le\mu F+\mathcal P\xi(L+|b|).
\end{equation}
Adding a centered linear charge at the start does not change this integral. For $v=0$ the result follows directly. On a line in direction $v$ with parameter $t$, add $bt$ to the function and subtract it at the starting point. For the resulting convex function $H$ there is no loss if it is monotone or its set of minima contains an interval of length two. Otherwise there are points $a,a+2$ with equal values $J$ enclosing a minimizer. This follows by continuity of $H(t+2)-H(t)$. Write $D=J-\min H$. In this interval the loss is at most $D$ by choosing the two endpoints. Outside it there is no loss. For example on the right use the two endpoints up to distance $1/2$ and subsequently move by $-1/2$ and $-5/2$. At distance at least three the gain is at least $D/4$ by convexity, on either side. From any good point, choose the direction in which the derivative of the log density is nonnegative. Up to parameter distance $100$ the density stays at least $\exp(-10^{-9}\cdot100^2)>9/10$ times its initial value by the curvature bound. From a good point in the interval, integrating the gain from distance $6$ through $100$ thus gives at least $94(9/10)(D/4)$ times the density at that point. Take the supremum over such points. This pays for all the loss on the good part, which has parameter length at most two. The loss on bad points is at most $3(L|v|+|b|)$. Integrate over the lines. With $b=0$ the operation commutes with any continuous nondecreasing scalar transformation, in particular taking a positive part above a threshold.

\paragraph{The correction body.} Fix $h=m^{-10}$. For a word let $V c=\sum_j c_jv_j$, $V_t c=\sum_{j\le t} c_jv_j$ and set
\[
 Q=\{c:\max_j|c_j|\le h,\ \max_t|V_t c|\le h\},\qquad Z=VQ .
\]
Both sets are compact, convex and centrally symmetric. Every prefix displacement of a member of $Q$ belongs to $Z$ by truncation. If $w$ is a unit vector with $\max_Z w\cdot x=r$, Hahn--Banach on the graph of the prefix map gives
\begin{equation}\label{weak}
 w\cdot Vc=\sum_j p_j c_j+\sum_t u_t\cdot V_t c,\qquad \sum_j|p_j|+\sum_t|u_t|\le r/h.
\end{equation}
Indeed the norm of the functional on the graph with maximum norm is $r/h$, and the dual of the product maximum norm is the sum norm. Thus $|w\cdot v_j|\le(1+|v_j|)r/h$. If $|c_j|\le3$ and the projections of all displacements off $w$ have norm at most $D$, the maximum vertical displacement $q$ satisfies $q\le(r/h)(3+D+q)$ by truncation. For $r<h/2$ this gives $q\le 2(r/h)(3+D)$.

For any linear functional $p$ of the coefficients let $B=\max_{Q\cap\ker V}p$. By extending its restriction to the kernel in the norm with unit ball $Q$, there exists $q$ such that $p-q\cdot V$ has norm $B$ on $Q$. It has a representation as on the right of~\labelcref{weak} with sum norm at most $B/h$. If $Z$ contains $R\B$ then $R|q|\le2\max_Q|p|$. In particular for the running charges in~\labelcref{pay} we can write the total as
\begin{equation}\label{gauge}
 l\cdot(x-o)+q\cdot(X_n-x)+p_0(c),\qquad
 |l|\le s,\quad B\le hs,\quad R|q|\le2hs .
\end{equation}
Indeed $l=\sum_j u_j$ and $p(c)=\sum_j(b_jc_j+u_j\cdot V_{j-1}c)$ satisfies $\max_Q |p|\le hs$. Here $p_0=p-q\cdot V$ has norm $B$ on $Q$. When changing the nominal start to $x+d$ with $d\in Z/4$, one may realize the nominal endpoint from $x$ by adding to the coefficients a lift of $d$ in $Q/4$ plus a minimizer of $p_0$ on $(Q\cap\ker V)/2$. This adds at most $-B/4$ to $p_0$. Every intermediate position changes by at most $2h$ and centers change by at most $h$. The correction is fixed before the signs in the block are seen. This saving is important because centering a running charge in a lower-dimensional game itself costs a small fraction of its norm.

\section{Comparing a Block}\label{sec:block}

A block consists of a word $I$, called its weak part, and optionally one last step. We call a word complete when $Z\supseteq\eta\B$. For the moment we use the slightly more general requirement that the body of the block contains $R\B$, and the body for $I$ has inradius $r\le R$. Here $R$ is between $\eta/2$ and $m\eta$, where $\eta$ is a sufficiently small fixed inverse polynomial. Use zero inradius on a proper subspace. We also allow $I$ to be empty. For the moment suppose we are working in the coordinates of the given law.

Take a convex terminal cost $G$, charges of size $s$, and a floor $k$. The floor means the opponent can stop at any state before taking a step for $k$ plus the charges incurred to that point. We will only apply the floor on paths inside the tube, where an additional exterior penalty is inactive. Use~\labelcref{gauge} for the whole block, and add $q\cdot(y-o)$ to $G(y)$, subtracting $q\cdot(x-o)$ at the start. Rewrite $p_0$ using only coefficients and positions \emph{before} the steps, relative to the starting point. The sum of the new norms is at most a polynomial times $B/h$ since $V_t c=V_{t-1}c+c_t v_t$. The polynomial here is independent of $R$. More explicitly write $p_0(c)=\sum_j [p'_j c_j+u'_j\cdot V_{j-1}c]$ with $\sum_j(|p'_j|+|u'_j|)\le (2+\max |v_j|)B/h$. For a nominal trajectory $Y$ from $y$ and an actual start $x$, after the correction the full cost is bounded above by
\begin{align*}
  &G(Y_n)+q\cdot(Y_n-o)+\sum_j[p'_j c_j+u'_j\cdot(Y_{j-1}-o)]\\
  &\qquad +(l-q)\cdot(x-o)-\Big(\sum_j u'_j\Big)\cdot(y-o)-B/4 ,
\end{align*}
where the $c_j$ on the right are nominal. This identity with the indicated saving follows by substitution in~\labelcref{gauge}. The initial affine terms have mean zero before changing $y$ from $x$. Combine any last step with the tilted terminal using~\labelcref{single}, including its residual charges. Thus for a last step $v_n$ the function just before this step is
\[
 U_0(y)=u'_n\cdot(y-o)+\min_{|a|\le 3/2}\max_{\sigma=\pm 1}
 \big[G(y+(a+\sigma)v_n)+q\cdot(y+(a+\sigma)v_n-o)+p'_n(a+\sigma)\big].
\]
Without a last step it is $U_0(y)=G(y)+q\cdot(y-o)$. Put $U=\max(U_0,k+D_1s)$.
The polynomial $D_1$ is chosen large enough to pay every charge up to a stop and all the tilts on the bounded paths below. It can depend on $1/\eta$. If no floor is wanted use $U=U_0$. We have
\begin{equation}\label{last}
 \mu U_0\le\mu G+\mathcal P\xi(\lip G+s),\qquad
 U_0\ge\inf G-\mathcal P s\quad\text{on }S .
\end{equation}

We claim that, outside an exceptional set of starts of measure at most $\mathcal P e$, the block admits strategies whose positions before the final step, or through the end if there is no final step, lie in $S+(R_d-1/(2m))\B$. Let $V_*$ be the optimal value subject to these intermediate bounds, the center bound below, and the floor if present. The last state after the optional last step is unrestricted in this comparison. We claim
\begin{equation}\label{comparison}
 \int_{\rm retained}(V_*-\mu U)\,d\mu
 \le -gR(\mu U-\min_S U)+\mathcal P e(\lip G+s)
\end{equation}
for a fixed inverse polynomial $g$. Use center bound $A_{d-1}+h$ here. When there is a floor, add $|k-\mu G|$ to $\lip G+s$ in the exceptional term. We prove~\labelcref{comparison} under the induction hypothesis. For clarity, the corresponding variable on the right of the pathwise comparison is
\begin{align*}
 &U(Y_{|I|})+\sum_{j\in I}[p'_j c_j+u'_j\cdot(Y_{j-1}-o)]\\
 &\qquad +(l-q)\cdot(x-o)-\Big(\sum_j u'_j\Big)\cdot(y-o)-B/4 .
\end{align*}
Here $Y$ is a nominal path from $y$ and $y-x\in Z/4$. Use the minimizing center for the optional last step before adding the correction. The displayed expression bounds both full payoffs at that step by~\labelcref{gauge}. On the bounded paths we construct, every term outside $U$ in this expression, and every actual partial sum of charges, has magnitude at most a fixed polynomial times $s$. Thus $U\ge k+D_1s$ makes the same expression an upper bound for every stopped payoff. One can extend any stopped path to the end of the block to apply this bound.

\subsection{The Distribution of the Nominal Start}

Contract the start by fraction $g_0R$ toward a minimizer of $U$ on $S$, with $g_0=m^{-10}$. Denote the resulting law by $\nu$. The displacement is at most $R/32$. Convexity saves $g_0R(\mu U-\min_S U)$ in the mean. Write $A=\nu|U-\nu U|\le 2(\mu U-\min_S U)$.
Take a unit direction $w$ realizing the inradius of $Z_I$, and coordinates $(y,z)$ along $w^\perp$ and $w$, respectively. Consider a symmetric John ellipsoid of the projection of $Z_I$ onto $w^\perp$ in its span. The projected body lies in the $\sqrt m$ dilate of that ellipsoid~\citep{John}. Include zero axes for missing dimensions. Let $P$ project onto the axes with radii less than $\rho$, and call the remaining axes strong. Each column's $P$ projection has norm at most $\mathcal P\rho$ by the singleton test in $Q_I$.

Under $\nu$ condition on $z$ and $Y=Py+\tau N$, with the noise above. Use the prescribed rescaling on $P$. The parameters will satisfy $\rho\ll\tau$ and $\eta\ll\rho$ with the polynomial separations specified below. Denote conditional expectations in the unscaled coordinates by $E_c$, and the average over the conditioning data by $E$. Set $B_0=E E_c|U-E_c U|$.
All starts in one conditional support have the same $z$ and differ by at most $2\sqrt m\tau$ on $P$. We can make a second contraction of each conditional support toward any point of it by fraction $\theta=R/\sqrt\tau$. Indeed, the strong displacement is at most $\theta\mathcal P$ and can be lifted in $Z_I$ using a fraction $\mathcal P\theta/\rho$ of its budget, at most $1/32$. Its extra vertical coordinate is at most $r/32$. The remaining displacement, including the first contraction, has norm at most $R/32+r/32+2\sqrt m R\sqrt\tau<R/8$ and can be lifted in the whole block. Thus the total change of start is in $Z/4$ as required in~\labelcref{gauge}. These are displacements in the current space, before any rescaling for the child.

\subsection{The Endpoint in the Omitted Direction}

On any retained projected path the displacements off $w$ have norm at most $2m^4$, since undoing the rescaling is a contraction. By~\labelcref{weak}, all vertical displacements during $I$ have modulus at most $s_0=10m^4 r/h$. This estimate also holds on every prefix. Let $t$ be a sufficiently small inverse polynomial with $s_0\le t$. Put $D_t U(y,z)=(U(y,z+t)-U(y,z))/t$, and $\beta=E_c D_t U$. In the child game use as terminal cost in unscaled coordinates
\[
 J(y)=\max_{a\in\{-s_0,s_0\}}\{U(y,z+a)-\beta a\}.
\]
This is convex with Lipschitz bound $L=\lip U$. By interpolation $U(y,z+a)\le J(y)+\beta a$ throughout the interval, and $J\ge U(\cdot,z)$. Choose the second contraction toward a minimizer of $J$ on the conditional support. Thus, with $E_c'$ denoting the contracted conditional law,
\begin{equation}\label{cond}
 E E_c' J\le \nu U-\tfrac12\theta B_0+2E E_c(J-U).
\end{equation}
Indeed $E_c J-\min J\ge E_c|J-E_c J|/2$ and the change of mean absolute deviation is at most twice the mean absolute change.

We detail the estimates for this replacement. The estimates use polynomial factors independent of $t,\rho,\tau,\eta$ except where indicated.
\begin{align}
 E|\beta|&\le \mathcal P(A+L\xi),\label{beta}\\
 E E_c(J-U)&\le \mathcal P s_0\big(B_0/t+t A+L\xi/t\big).
 \label{secant}
\end{align}
For~\labelcref{beta} bracket the slope by backward and forward slopes at the fixed scale $m^{-55}$, larger than $t$. On good points translate the density by this distance and use comparability, subtracting $\nu U$ before bounding the two values. On bad points use $L$. The good-point conditions continue to hold for $\nu$ by the change-of-law rules.

For~\labelcref{secant}, convexity bounds $J-U$ above by $s_0\big(|D_tU-\beta|+D_tU-D_{-t}U\big)$.
The first term in parentheses has expectation at most $\mathcal P(B_0+L\xi)/t$. To see this take the conditional center of $U$ at $(z,Y)$ and the corresponding center at $(z+t,Y)$, and use their difference quotient instead of the conditional mean at a cost of at most a factor two. Centers can be clipped to the range of $U$ on $\supp\nu$ and chosen arbitrarily in that range off the support of the conditioning variables. The translation in $z$ on good points has density ratio at most two and does not change the likelihood of $Y$ given $y$. Bad points cost at most $\mathcal P L/t$ each.

For the second term we spell out a boundary detail. Multiply the density of $\nu$ by a cutoff equal to one on good points, between zero and one elsewhere, supported within distance $3m^{-55}$ of the good set along each vertical line. Such a cutoff is obtained by convolving the indicator of its $2m^{-55}$ vertical neighborhood with a smooth one-dimensional probability density of radius $m^{-55}$. One may take the good set closed by using a compact subset and passing to the limit. Its first two vertical derivatives are bounded by fixed polynomials. On this neighborhood, enlarged by $t$, the log-density derivative bounds and comparability hold. Transfer the centered second difference to the cut-off density by translation, subtracting $\nu U$ from $U$. The resulting density difference is bounded in absolute value by $\mathcal P t^2$ times the original density, by two integrations of the second derivative. Divide by $t$ and charge at most $2L\xi$ for the discarded part. This proves~\labelcref{secant}.

\subsection{Using the Projected Game}

For this paragraph let $y_0$ denote the horizontal part of the nominal starting point. For any admissible path of the child, with projected positions $y_j$, the endpoint tilt of the omitted motion $a$ has the explicit approximation
\[
 \left|\beta a-\beta\left(\sum_{j\in I}p_j c_j+\sum_{j\in I}(u_j)_{w^\perp}\cdot(y_j-y_0)\right)\right|\le |\beta|s_0 r/h ,
\]
where $p_j,u_j$ refer to~\labelcref{weak} on $I$. In particular the tilt introduces no dependence on future decisions in the chosen starting displacement.

Use the projected word of $I$ in the rescaled coordinates. Its positions lift at fixed height $z$ to the projected motion from the twice-contracted nominal start. The true motion from that start adds its vertical displacements. The lifted projected states lie within $R_{d-1}$ of $S$, because their starting support is a contracted slice inside $S$ and the inverse rescaling contracts distances.

In addition to $J$ the child must pay $\beta$ times the vertical endpoint displacement of $I$. Use the displayed approximation. The new charges have sum norm at most $\mathcal P r|\beta|$ after rewriting in terms of positions before steps, including displacement from the start. A term in the starting position can be placed at the first step. If $I$ is empty these extra charges vanish. Centering the displacements does not add a constant, because each is a difference from the start. For the residual charges from $p_0$ on $I$ let $o_c'$ denote the conditional mean of the twice-contracted nominal start in the original coordinates. For $j\in I$ write
\[
 u'_j\cdot(Y_{j-1}-o)
 =(u'_j)_{w^\perp}\cdot(y_{j-1}-(o_c')_{w^\perp})+u'_j\cdot(o_c'-o)+\epsilon_j,
 \qquad |\epsilon_j|\le |u'_j|s_0 .
\]
The resulting error is at most $\mathcal P B s_0/h$. Undoing the rescaling does not increase the norms of linear tests. Upon averaging, the change in the centered constants costs at most $\mathcal P(B/h)(g_0R+\theta)$, since without the two contractions the conditional means average to $o$. A last-step residual charge is already in $U_0$. In particular, writing $y$ for the full nominal start, the combined constant from the residual terms has average
\[
 \E\left[\sum_{j\in I} u'_j\cdot(o_c'-o)-\sum_j u'_j\cdot(y-o)\right]
 =-\sum_{j\notin I} u'_j\cdot(\E y-o),
\]
where $\E$ averages over the start and observations. This has the asserted bound. The $q$ term subtracted in~\labelcref{gauge} is evaluated at the original start, as the endpoint including corrections equals the nominal endpoint.

Apply the induction hypothesis with $E_c'$ and undo the changes of coordinates. Use the deterministic lifts and the kernel saving in~\labelcref{gauge} on the whole block. Every path is then in the indicated tube up to the last step, since $s_0+2h<1/(2m)$. The center bound follows from the reserved slack. If a floor is used, $D_1$ can be chosen so that the raised terminal in tilted coordinates also bounds every stopped payoff after the initial affine terms and kernel saving are included. This follows from $|q|\le 2hs/R$, $B\le hs$, and the polynomial bounds on positions, including one last step. The fee from the child is at most
\[
 \mathcal P\lambda(B/h+r E|\beta|)+\mathcal P e(L+s).
\]
Exceptional terms here and in the preceding comparisons include possible discarded constants and conditional means. Subtract a common reference $\mu U$ before discarding points. On all relevant supports the differences from this reference are bounded by $\mathcal P(L+s)$, since $U$ is Lipschitz, $|\beta|\le L$ and the shifts and charges are bounded. Thus integration of the conditional conclusion with its exceptional sets costs at most $\mathcal P e(L+s)$. To be precise about random observations, the pointwise optimal cost at an original start is bounded by the comparison cost for every observation for which the child is feasible. Let $A_*$ be the event that the child is feasible on the joint space of starts and observations, and $T_*$ the set of feasible original starts for the comparison. Then $A_*\subseteq\{x\in T_*\}$, so $\mu(T_*^c)\le\Pr(A_*^c)$. To integrate the centered value over $T_*$ use the child estimate on $A_*$ and charge the uniform absolute bound on $\{x\in T_*\}\setminus A_*$. The latter bound follows directly from the state and charge bounds, allowing also $|k-\mu G|$ when a floor is present.

In more detail, ignoring an additive $\mathcal P e(\lip G+s+|k-\mu G|)$ with the floor term omitted when absent, the quantity $\mu U+\int_{T_*}(V_*-\mu U)\,d\mu$ is at most
\begin{align*}
 & E E'_c J-B/4\\
 &\quad+\mathcal P\big[(\lambda+g_0R+\theta+s_0)B/h
                   +(\lambda+s_0)r E|\beta|\big].
\end{align*}
Here the initial term $(l-q)\cdot(x-o)$ integrates to zero. The only other occurrences of $q$ are in $U$, so a factor $1/R$ in its size causes no loss in the comparison. Combining~\labelcref{cond}--\labelcref{secant} with the first contraction, the errors other than $\mathcal P e(\lip G+s+|k-\mu G|)$, with the floor term omitted when absent, are at most
\begin{equation}\label{error}
 \mathcal P\left[
  R(B_0/t+t A)+(R+\lambda)R A
   +(\lambda+R+\theta)B/h
 \right].
\end{equation}
They are to be deducted from the savings $g_0R(\mu U-\min_S U)+\theta B_0/2+B/4$. For instance, the two fees involving $\beta$ are bounded by $\mathcal P(r^2+\lambda r)E|\beta|$ from the vertical displacement error and the child fee. Substituting~\labelcref{beta} yields the middle term in~\labelcref{error}. The $B$ terms come from the residual payment, centering and the substitution of projected positions. The factors in~\labelcref{error} are independent of the small parameters except for $h$, already fixed. In particular $1/R$ for the affine term $q$ only occurs in the exceptional bound or the choice of $D_1$. To see the choices explicitly, let $H$ bound the polynomial factor in~\labelcref{error}. It suffices to impose
\[
 H(t+R+\lambda)\le g_0/4,\qquad H\sqrt\tau\le t/4,\qquad H(\lambda+R+\theta)\le h/8,
\]
since $A\le 2(\mu U-\min_S U)$. First choose $t<m^{-55}$ small enough that $Ht\le g_0/12$, then $\tau$ small enough for the second inequality and the weak-axis displacement bound. Next take $\rho$ small enough for the noise requirement $\mathcal P\rho/\tau\le m^{-100}$. Then take $\eta$ small enough for the shifts, regularity and the $R,\theta$ terms, using $R\le m\eta$ and $\theta=R/\sqrt\tau$. Finally choose $\lambda$ small enough for the two remaining terms. This proves~\labelcref{comparison} with, for example, $g=g_0/4$. If $I$ is empty the first contraction and correction alone suffice, with the last step evaluated at the nominal start.

\subsection{A Leftover Piece of Arbitrarily Small Inradius}\label{leftover}

Take blocks greedily from the left, removing the shortest complete prefix each time. The body of a prefix is contained in that of any longer prefix, by zero extension. Thus each full block has a weak prefix followed by one step. A possible incomplete piece is at the right end, so it is handled first in the backwards construction. If the span is proper, disintegrate on the orthogonal complement and apply the induction hypothesis, integrating the initial biases of centered charges. With no floor this incurs at most $\lambda s+\mathcal P e(\lip G+s)$ above $\mu G$. For a floor use the terminal $\max(G,k+Ds)$ with $D$ large enough to cover all differences between stopped and terminal charges on the permitted paths. All lifted paths are in the smaller tube. The zero-charge positive-part estimate is available with the same exceptional bound.

Otherwise let $r_i$ be the radii of a John ellipsoid of its body. Some $r_i<\eta$. For each such axis observe the initial coordinate with noise width $r_i/\eta$ and rescale as above. Each step in this coordinate was at most $\mathcal P r_i$ by the singleton test, so the sensor requirement holds. Every prefix displacement from $Q$ has coordinate at most $\sqrt m r_i$ by truncation. Thus after rescaling, each has norm at most $h+m\eta\le2h$, while the new coefficient body is contained in the old one. The new endpoint body is between one half of the rescaled body and the rescaled body. Its inradius lies between $\eta/2$ and $\sqrt m\eta$. Use~\labelcref{comparison} with the whole word weak and no last step, taking $R=r$ equal to this new inradius. In the rescaled comparison the linear charges are recentered, leaving a constant bounded by $\mathcal P s$ whose average vanishes. The inverse map contracts distances and the terminal Lipschitz constant does not increase. In taking account of a floor we may increase the floor parameter by $\mathcal P s$ before the comparison. The affine tilt $q\cdot(x-o)$ in conditional coordinates is centered and bounded in magnitude by $\mathcal P s$ on the conditional support. Inside a maximum one can move it outside by adding the same bound to the floor. Thus for the feasible original starts $T_*$ the integral of $V_*-\mu G$ over $T_*$, plus $\mu G$, is at most
\begin{equation}\label{left}
 \mu\max(G,k+D_2 s)+\lambda s+\mathcal P e(\lip G+s+|k-\mu G|),
\end{equation}
with no floor terms if absent. Here $D_2$ is a fixed polynomial. The index accounting allows one change for the preliminary observation here or the fixed contraction in \Cref{repeat}. The block argument uses one contraction, one slice, one observation and one more contraction before invoking induction. This is within the allowance of six changes per dimension lost. We have $\mu(T_*^c)\le\mathcal P e$. We again integrate pointwise optimal values, so there is no common-observation requirement.

\section{Repeating Blocks without Paying for Their Number}\label{repeat}

Use the partition in \Cref{leftover}. A bound with an additive error at each block would still depend on the length. We will make that error proportional to a decreasing scale, replenished only by the given charges. The player needs to certify a feasible suffix on just a sublevel of the stored cost. We penalize crossing that sublevel when the scale grows. To bound the price of this penalty we keep several upper-tail estimates, with each estimate paying for a small change of threshold in the next one.

To avoid confusion with the charge of one block write $s_{\rm tot}$ for the sum in~\labelcref{pay}. At a cut we will store a convex function $F$, a Lipschitz bound $L>0$ and a nominal cost $M$. Our requirements are
\begin{align}
 &\lip F\le L,\qquad F\ge M-aL,\qquad \mu F\le M,\label{mean}\\
 &\mu\pos{F-M-b_iL}\le \alpha_i L,\quad 0\le i\le N,\label{tail}\\
 & F(x)\le M+cL\ \Longrightarrow\
 \text{there is a feasible suffix strategy at $x$ of cost at most $F(x)$}.\label{valid}
\end{align}
In particular the sublevel in~\labelcref{valid} must be in the permissible tube. The constants in this section are new. Write $u=g\eta$ and fix $\kappa=m^{-12}\eta$, decreasing it by a fixed polynomial factor if needed. Choose $c=m^{-5}$, $b\ll c\min(u,\kappa)$, and $a\ll b$, all inverse polynomials. Let $N=\lceil 3T\rceil$, $b_i=b(1+i/N)$, and $\alpha_i=\max(2^{-i}\alpha, K e)$.
Here $K$ will be a sufficiently large polynomial and $\alpha$ is a small inverse polynomial. We detail the order of choices below.

At the end take $M=\mu f$ and $L=L_0$ a sufficiently large polynomial times $\lip f+s_{\rm tot}$. For zero size we can instead take any positive $L_0$, since the payoff is constant and only feasibility is at issue. Use $F(x)=\max\{f(x),M-aL+L\dist(x,S)\}$.
On $S$ we have $|f-M|\le aL/2$, giving all the conditions, with zero tails.

\subsection{One Backwards Update}

For any block with charge size $s$, let
\begin{equation}\label{scale}
 L'=(1-\gamma)L+P s,\qquad M'=M+\lambda s+\delta L .
\end{equation}
Here $P$ is a large polynomial, $\gamma$ a small inverse polynomial, and $\delta=K_0 e$ for a sufficiently large polynomial $K_0$. We assume $\delta\ll a\gamma$.

Write $D$ for a polynomial large enough to bound per unit $s$ all path charges up through first exit of the tube, allowing a further step and a unit enlargement. Choose it large enough to bound the sum of the absolute values of any accrued charge and the fixed correction charge below, per unit $s$. Use as terminal cost of this block
\begin{equation}\label{tilt}
 G=F+t\pos{F-M-bL},\qquad t=\frac{(cP+2D)s}{(c-b)L}.
\end{equation}
Then $G\ge F$, $\mu G\le M+2P\alpha s$ when $Ke\le\alpha$, and
\begin{equation}\label{safe}
 F(x)>M+cL\ \Longrightarrow\ G(x)>M'+cL'+Ds .
\end{equation}
Indeed at $F=M+cL$ we have $G=M+cL+(cP+2D)s$, and $\delta<c\gamma$.

Let $W$ be the optimal value on the block without state constraints, with terminal $G$ and its given charges, center bound $A_{d-1}+h$, and the option of stopping just before any step for the accrued charges plus
\[
 k+L'\dist(x,S+(R_d-1/(4m))\B),\qquad k=M'-aL'.
\]
For a complete block use the fixed contraction $C x=o+(1-\kappa)(x-o)$. It can be implemented by a correction depending linearly on $x-o$ for $x$ in $S+3\B$. Indeed lift $\eta$ times the coordinate unit vectors in $Q$ and use linearity. The sum of the absolute multipliers is at most $\kappa\sqrt m(m^4+3)/\eta<1$. The actual path from $x$ thus has the same endpoint as the nominal path from $Cx$, and differs along the way by at most $2h$. To be precise, if $d_j$ are the coefficients of the chosen lift of $Cx-x$, the total extra charge is
\[
 l(x-o)=\sum_j\big[b_jd_j+u_j\cdot(x-Cx+V_{j-1}d)\big].
\]
This linear function has Lipschitz constant at most $s\kappa(1+h\sqrt m/\eta)$, by the individual lift bounds. It is bounded by $Ds$ on $S+3\B$. For the incomplete update take $C$ to be the identity and $l=0$. Put
\begin{equation}\label{new}
 F'(x)=\max\{ W(Cx)+l(x-o),\ M'-aL'+L'\dist(x,S)\}.
\end{equation}
For complete blocks the Lipschitz constant is at most $L'$ since
\[
 (1-\kappa)\big[\max((1+t)L,L')+s\big]+\lip l\le L'.
\]
Indeed $\gamma\ll\kappa$, $b/c\ll\kappa$ and $P$ is sufficiently large compared to $(D/c+1+\lip l/s)/\kappa$, omitting the last ratio when $s=0$. The lower bound in~\labelcref{mean} holds by construction. For~\labelcref{valid}, $F'(x)\le M'+cL'$ implies $x\in S+(a+c)\B$. The nominal states before each move stay within $S+(R_d-1/(4m)+a+c+2D/P)\B$ by the stopping option and the bound on charges up to the first exit. More explicitly, at the first state beyond this radius the accumulated charges and $l$ together are bounded below by $-2Ds$, and the stop would violate the value bound. The corrected states are therefore admissible, and the centers still have magnitude at most $A_d$. At the end, the full nominal charges plus $l$ are bounded below by $-Ds$, so the terminal $G$ is at most $M'+cL'+Ds$ on every path. By~\labelcref{safe} the stored suffix is valid there. Concatenating its strategy and using $G\ge F$ proves the cost assertion.

\paragraph{The incomplete update.} For this update only, initialize with $L=2L_0$, $M=\mu f$ and $F$ the maximum of $f$ and $M-aL+(L/2)\dist(x,S)$. For this choice $\lip F\le L/2$, $\mu F=M$, all tails vanish, and $F\le M+cL$ still ensures $x\in S+2(a+c)\B$. Use stopping slope $L'/2$ instead of $L'$ in $W$. Double the small margin $a+c+2D/P$ in the first-exit check. Then $\max((1+t)L/2,L'/2)+s\le L'$ with the identity map. This changes the initial scale by a factor of at most two.

\subsection{The Mean Estimate}

The law of $Cx$ uses one of the available contractions. Integrals of convex functions cannot increase under this contraction by Jensen. Apply the block comparison to this law. All the strategies of that comparison make the stopping penalty equal to $k$ before each step. In the mean comparison increase its floor to $k+2Ds$ to cover the outer maximum in~\labelcref{new} on $S$ and the possible negative fixed charge. We integrate the linear term $l$ with mean zero. The exceptional sets introduce at most $\mathcal P e(L+s)$ here and below. To see this even for the unrestricted dynamic value $W$, on the retained set the bounded comparison strategies give an upper bound $M+\mathcal P(L+s)$, and a stop at the first state bounds it below. On the rest of $S$ use the Lipschitz bound and diameter, since the retained set is nonempty. The same reasoning applies to the tail comparisons.

Write $\nu$ for the law of $Cx$ in this paragraph and $\bar U=\nu U_0$. After the last-step estimate~\labelcref{last} we have
\[
 \bar U\le M+2P\alpha s+\mathcal P e(L+s),\qquad U_0\ge M-aL-D_3s\quad\text{on }\supp\nu .
\]
Here $D_3$ is independent of $P,\gamma,\alpha$. The lower bound uses $G\ge M-aL$. The floor raises $U_0$ to $U=\max(U_0,k+D_4s)$ for a fixed polynomial $D_4$. Take $aP\ge D_3+D_4+\lambda$, increasing $P$ also to cover the analogous raised floor in~\labelcref{left}. The change on this support is at most $U-U_0\le 2(\gamma+\delta/a)\pos{M-U_0}$.
In fact the threshold is below $M$ and the ratio of the increase to $M-U_0$ is largest at the lower endpoint $M-aL-D_3s$. Put $J=\bar U-\min_{\supp\nu}U_0$. Then $\nu\pos{M-U_0}\le J+\pos{M-\bar U}$. To absorb the clipping loss we need a lower bound on $\nu U-\min U$. If $\min U_0\ge M$ there is no clipping. Otherwise the increase of the minimum is at most $2(\gamma+\delta/a)(J+\pos{M-\bar U})$. Hence~\labelcref{comparison} gives
\[
 \mu F'\le \bar U-uJ+4(\gamma+\delta/a)(J+\pos{M-\bar U})+\mathcal P e(L+s)\le M'.
\]
Take $\gamma\ll u$, $\alpha P\ll\lambda$, $K_0$ sufficiently large and use $\mathcal P e\ll\lambda$. In particular the term in $J$ has nonpositive net coefficient, and $\bar U+4(\gamma+\delta/a)\pos{M-\bar U}\le\max(M,\bar U)$. In the incomplete update, apply~\labelcref{left} directly. The initialization satisfies $F\ge M-aL/2$ on $S$, so the raised floor has no effect there. Since $s\le s_{\rm tot}\le L$ in this first update, all exceptional errors $\mathcal P e(L+s)$ are covered by $\delta L$ after choosing $K_0$ sufficiently large. This leaves the full $\lambda s$ available for~\labelcref{left}.

\subsection{Tail Estimates}

Fix $i$ and set $H=\pos{G-M'-b_i L'+Ds}$.
Use the zero-charge comparison on $H$ with no floor. For retained starts it bounds $\pos{F'-M'-b_iL'}$ because all preterminal positions lie inside the smaller tube, $k+Ds\le M'+b_iL'$, and the full charges including $l$ are bounded by $Ds$. In particular one can use a different strategy for each upper estimate since all are upper bounds on the same scalar optimum. In a complete block the last-step transform of $H$ is nonnegative and has minimum zero on $\supp\nu$. Here are details. On $F\le M+bL/2$ the function $H$ vanishes by the scale inequalities. This set has $\mu$-mass at least $1-2a/b$ by~\labelcref{mean}, and its complement has $\nu$-mass at most $4a/b$ by the same argument and Jensen. There exists a good point of $\nu$ in the set on a line with intersection of parameter length greater than two. Indeed the total mass in the set on lines of length at most two is at most $\xi+2/90$. On each such line the density at any good point is at most $1/90$ times the integral of the density on that line, by the favorable direction estimate used in~\labelcref{single}. For the zero vector this is immediate. At such a point one can place both endpoints within the intersection using a center of magnitude at most $3/2$. Thus~\labelcref{comparison},~\labelcref{single} and Jensen give
\begin{equation}\label{taileq}
 \mu\pos{F'-M'-b_iL'}\le (1-u)\mu H+\mathcal P e(L+s).
\end{equation}
For the incomplete block omit the factor $1-u$. In that case $H$ vanishes on $S$ at initialization.

On $F\ge M+bL$, the expression inside the positive part defining $H$ is at most $(1+t)(F-M-b_i L)+b_i\gamma L$, since $t(b_i-b)L\le(b_iP-D)s$.
This follows by substitution, using $2b\ll c$ and $bP\gg D$. Below $M+bL$ the same upper bound with multiplier one holds. Therefore
\[
 \mu H\le (1+t)\alpha_i L + b_i\gamma L\,\mu\{F>M+b_i(1-\gamma)L\}.
\]
For $i=0$ bound the probability by one. For $i>0$ it is at most $2N\alpha_{i-1}/b$ by the preceding tail inequality at level $i-1$, as $\gamma<1/(4N)$. Choose $\gamma$ small enough that $b\gamma\ll u\alpha$ and $N\gamma\ll u$. Since $\alpha_{i-1}\le 2\alpha_i$, the probability term contributes at most $u\alpha_i L/8$ for all $i$. Also $(1+t)L\le (1+u/8)(L+Ps)$ by the choices of $b/c$ and $P$. Take $K$ large enough that $\mathcal P e(L+s)\le (u/8)\alpha_i(L+Ps)$. Thus the right side of~\labelcref{taileq} is at most $(1-u/2)\alpha_i(L+Ps)\le\alpha_i L'$. In the incomplete update the only cost is the exceptional term, again at most $\alpha_i L'$. This restores~\labelcref{tail}.

\subsection{End of the Induction}

For clarity, after the choices following~\labelcref{error}, the fixed contraction fraction and all constants for charge and tube bounds are fixed independently of the tail parameters. Choose $c$, then $b$, then $a$, then $P$ large enough for the finitely many requirements above. Choose $\alpha$, then $\gamma$ sufficiently small, all inverse polynomials. Take the initialization polynomial large enough. The polynomial error factors can now be bounded independently of $C,K,K_0$ since $Ke\le\alpha$ and $K_0e\ll a\gamma$ are used only as upper bounds. Choose $K,K_0$ and finally $C$. No parameter of an update depends on the number of blocks.

Summing $\gamma L=L-L'+P s$ over the successive backwards updates gives
\[
 \gamma\sum_{\rm updates}L=L_{\rm initial}-L_{\rm final}+P s_{\rm tot}\le 2L_0+P s_{\rm tot}.
\]
Thus the total contribution $\sum\delta L$ is bounded by $\mathcal P e(\lip f+s_{\rm tot})$ for positive initial size. The final scale is at most $2L_0+P s_{\rm tot}$. At the very beginning the set where $F>M+cL$ has measure at most $\alpha_N/(c-2b)\le\mathcal P e$ by~\labelcref{tail}. On the remaining starts use~\labelcref{valid} and~\labelcref{mean}. The deleted integral of $F$, after centering at $M$, is nonnegative. Also $M-\mu f$ is nonnegative. Thus the retained integral of the true cost minus $\mu f$ is at most $M-\mu f\le \lambda s_{\rm tot}+\mathcal P e(\lip f+s_{\rm tot})$. This proves the asserted centered integral bound and feasibility with $e_d=m^C e$ for sufficiently large $C$. For zero size only the feasibility conclusion is needed. This completes the induction.

\section{Online Beck--Fiala at Very Small Failure Probabilities}\label{app:small}

For failure probabilities below $e^{-d}$, we refine the bound of \Cref{upper}. The refinement is better, for example, when $d\to\infty$ and $\log(2+(d\log m)/\log(6n/\delta))=o(\log d)$.

\begin{proposition}\label{prop:highH}
Suppose $2\le d\le m$, $\|v_i\|_\infty\le1$ and $\|v_i\|_2^2\le d$ for all $i$. Let $0<\delta\le1/4$ be such that $H=\log(6n/\delta)\ge d$. The online radius in the infinity norm at failure probability $\delta$ is
\[
 O\!\left(\sqrt H\left(\sqrt{\log(2d)}+\min\{\log(2d),\,\log(2+(d\log m)/H)\}\right)\right).
\]
\end{proposition}
\begin{proof}
If the minimum is $\log(2d)$, the bound follows from \Cref{upper} since $d\le H$. For the other term, let $a=H/d\ge1$ in this proof, set $k=\lceil\log(2+(\log m)/a)\rceil$ and $B=C\sqrt{H(\log(2d)+k^2)}$ for a sufficiently large absolute $C$. Use the product law $\pi$ of $x_i=B s_i$ with density of $s_i$ proportional to $\exp(-a s_i^{2k})$. Rescaling gives $\E\exp(a s_i^{2k}/2)=2^{1/(2k)}\le2$. In particular, $\Prob\{\|x\|_\infty>4B\}\le2m\exp(-a4^{2k}/2)\le1/2$, since $4^{2k}\ge(2+(\log m)/a)^2$.

The second derivative of $a t^{2k}$ at $t=s_i+u$ for $|u|\le 1/(10k)$ is bounded by $C_1 k^2 a(1+s_i^{2k})$, by separating $|s_i|\le1/2$ and its complement. For a fixed step $v$ with $\|v\|_\infty\le1$ and $\sum_i v_i^2\le d$, independence and concavity of $x^{v_i^2}$ give
\[
 \log\E_\pi\exp\left(\frac a2\sum_i v_i^2s_i^{2k}\right)\le d\log 2 .
\]
By Markov's inequality, outside a set of $\pi$-measure at most $e^{-24H}$ the second derivative of the negative log density along $x+tv$, $|t|\le1$, is bounded by $C_2 k^2(ad+H)/B^2\le1$. Here $ad=H$ and $1/B\le1/(10k)$. We have $A_{\lceil H\rceil}\le B$ by the walk estimate in the proof of \Cref{sparse}. Use \labelcref{hybrid} with $D=4$, multiplying $F$ by $H/(8B)$ and using $\lceil H\rceil$ steps in its definition. The exceptional mass is at most $2e^{-49H/8}+2e^{5H/8-24H}<e^{-H}$ and the support radius is $104B$. The stationary coupling of \Cref{sec:coupling} keeps all signed prefix sums at norm $O(B)$ except with probability at most $3ne^{-H}=\delta/2$.
\end{proof}

\end{document}